\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{enumitem,xcolor,tikz}
\usetikzlibrary{arrows.meta}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt}
\definecolor{linkblue}{RGB}{31,65,91}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ab}{\operatorname{ab}}
\newcommand{\LCS}{\operatorname{LCS}}
\newcommand{\editfull}{\mathrm d}

\newcommand{\infl}{\mathcal I}
\newcommand{\Sol}{\mathbb S}
\newcommand{\flowline}{\ell}
\newcommand{\defn}[1]{\textup{\textbf{#1}}}
\newtheorem{introtheorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\title{The Pisot substitution conjecture via edit exponents}
\author{Andrew Best and Yuval Peres\\[3pt]
	\small Beijing Institute of Mathematical Sciences and Applications}
\date{December 2026}

\begin{document}
	\maketitle
	\begin{abstract}
		We prove that the shift generated by an irreducible Pisot substitution and the associated tiling flow have pure point spectrum. The proof compares two words obtained by substituting $k$ times into $ab$ and $ba$. Lay out the words as labeled intervals, starting at the same point. Their lengths grow as $\lambda^k$, where $\lambda>1$ is the factor by which substitution stretches lengths. We show that for some $\varepsilon>0$ the intervals that fail to coincide have total length $O(\lambda^{(1-\varepsilon)k})$. To prove this estimate, we represent words by lattice paths and construct a collection of differences of paths on which substitution produces cancellation. These differences span the space of cycles over a field of rational functions. Applying the estimate to the periodic repetition of $ab$ gives pure point spectrum by a criterion of Barge, \v{S}timac, and Williams.
	\end{abstract}
	
	\section{Introduction}\label{sec:intro}
	\subsection{The conjecture}
	
	Fix a finite nonempty \defn{alphabet} $\mathcal A=\{1,\ldots,d\}$. A \defn{word} is a finite string of letters from $\mathcal A$. A \defn{substitution} $\sigma$ assigns a nonempty word to each letter and acts on words by concatenation. We use the row convention for its \defn{incidence matrix} $M$, whose entries are
	\[
	M_{ij}=\#\{\text{occurrences of }j\text{ in }\sigma(i)\}.
	\]
	A substitution is \defn{primitive} if some power of $M$ has strictly positive entries. An \defn{algebraic integer} is a root of a monic polynomial with integer coefficients. A \defn{Pisot number} is a real algebraic integer $\lambda>1$ such that every other root of its minimal polynomial over $\Q$ has modulus less than one.
	We call $\sigma$ an \defn{irreducible Pisot substitution} if the characteristic polynomial of $M$ is irreducible over $\Q$ and has a Pisot root $\lambda$.
	Such a matrix is primitive, and $\lambda$ is its \defn{Perron eigenvalue}, the positive eigenvalue of largest modulus (Lemma~\ref{le:primitive}).
	
	A \defn{factor} of a word or a sequence is a consecutive string of its letters.
	A \defn{prefix} is an initial string, which may be empty. A \defn{proper prefix} is shorter than the whole word. Write $\sigma^k$ for $k$ successive substitutions, with $\sigma^0$ the identity. The \defn{substitution shift} $\Omega(\sigma)$ is the set of two-sided sequences $x\in\mathcal A^{\Z}$ for which every finite factor occurs in some $\sigma^k(a)$.
	The \defn{shift map} $T$ is given by $(Tx)_j=x_{j+1}$.
	We call a finite word \defn{legal} if it occurs in a sequence in $\Omega(\sigma)$.
	We use the \defn{product topology}, in which nearby sequences agree on a long interval of indices around zero. For a primitive substitution of Perron eigenvalue greater than one the shift is \defn{minimal}, meaning that every orbit is dense \cite[Section~5.2]{queffelec}, and \defn{uniquely ergodic}, meaning that it has a unique invariant Borel probability measure \cite[Section~5.4, Theorem~5.6]{queffelec}. We denote this measure by $\nu_\sigma$.
	
	The same words determine a dynamical system in continuous time. Fix a positive column $h$ with $Mh=\lambda h$. Its entries $h_i$ are the \defn{Perron tile lengths}. A \defn{tile} of label $i$ and start $s$ is the half-open interval $[s,s+h_i)$ together with its label. Reading a sequence $x\in\Omega(\sigma)$ from left to right gives a \defn{tiling} of $\R$ by placing its tiles consecutively. Let $\mathcal X_\sigma$ consist of all these tilings and their translates. For $P\in\mathcal X_\sigma$ write $S_tP=P-t$ for the tiling obtained by subtracting $t$ from each start. The action $(S_t)_{t\in\R}$ is the \defn{Perron tiling flow}. Its invariant probability is described in Section~\ref{sec:tilings}.
	
	For either action, an \defn{eigenfunction} is a nonzero square-integrable function $g$ that satisfies an eigenvalue equation with respect to its invariant probability. For the shift the equation is $g\circ T=zg$, where $|z|=1$. For the flow it is $g\circ S_t=\exp(2\pi i\xi t)g$ for every $t\in\R$, where $\xi\in\R$. The equations are understood in $L^2$.
	An action has \defn{pure point spectrum} if the linear span of its eigenfunctions is dense in $L^2$. For an ergodic action this says that, up to measurable isomorphism, the dynamics are translations on a compact abelian group with Haar probability measure \cite{Walters}.
	
	\begin{introtheorem}[Pisot substitution conjecture]\label{th:pisot}
		For every irreducible Pisot substitution, the substitution shift and the Perron tiling flow have pure point spectrum.
	\end{introtheorem}
	
	For the Tribonacci substitution $a\mapsto ab$, $b\mapsto ac$, $c\mapsto a$, Rauzy constructed a measurable isomorphism from the shift to a translation of the two-dimensional torus \cite{Rauzy1982}. The two-letter case follows from work of Barge and Diamond and of Hollander and Solomyak \cite{BargeDiamond,HollanderSolomyak}. Akiyama, Barge, Berth\'e, Lee, and Siegel survey its geometric and spectral formulations \cite{ABBLS}.
	Nakaishi \cite{Nakaishi} proposed a proof through a geometric representation by compact sets. However, we were not able to verify his Proposition 5.
	
	\subsection{What two transposed letters tell us}
	
	The geometric meaning of $Mh=\lambda h$ is that the tiles for $\sigma(i)$, placed consecutively, fill an interval of length $\lambda h_i$. We may therefore replace one tile of label $i$ by the word $\sigma(i)$ after multiplying its interval by $\lambda$. Two tiles \defn{coincide} if they have the same label and the same start. We will prove that, after repeated substitution, almost all of the tiles for $ab$ coincide with tiles for $ba$.
	
	Here is a way to count coincidences. For a word $w=w_0\cdots w_{m-1}$, write $|w|=m$ for its length and $w_{[i,j)}=w_i\cdots w_{j-1}$.
	Its \defn{abelianization} $\ab(w)\in\Z^d$ is the column whose $i$th entry counts occurrences of $i$. Its \defn{geometric length} is $H(w)=h^\top\ab(w)$. If the first tile starts at zero, the tile for $w_j$ starts at $H(w_{[0,j)})$. Recording the start together with its letter gives the \defn{position-tagged word}
	\[
	w^\#=\bigl((w_j,H(w_{[0,j)}))\bigr)_{0\le j<|w|}.
	\]
	A \defn{common subsequence} of two words is a sequence obtained from each by deleting letters and retaining the order of the remaining letters.
	Write $\LCS(u,v)$ for its greatest possible length. The \defn{edit distance} used here is
	\[
	\editfull(u,v)=\tfrac12(|u|+|v|)-\LCS(u,v).
	\]
	At equal lengths this is the number of deletions from each word needed to obtain a longest common subsequence. The starts in a tagged word increase strictly. Thus two tagged words can match all their coincident tiles in order. For distinct letters $a,b$, put
	\begin{equation}\label{eq:aligned}
		A_k(a,b)=\editfull\bigl((\sigma^k(ab))^\#,(\sigma^k(ba))^\#\bigr).
	\end{equation}
	Both words consist of the same two substituted blocks, in opposite orders.
	Hence $A_k(a,b)$ is precisely the number of tiles of the first word that fail to coincide with a tile of the second. For example, $A_0(a,b)=2$, whereas the untagged words $ab$ and $ba$ have edit distance one.
	
	To see how this count behaves under substitution, draw the \defn{lattice path} $\mathcal E_p(w)$ that starts at $p\in\Z^d$ and takes a unit step in direction $e_i$ each time the letter $i$ occurs. Here $e_i$ is the $i$th coordinate vector. Regard the path as the sum of its oriented edges. A finite rational linear combination of such edges is an \defn{edge chain}. Its \defn{coefficient norm} $\|c\|_1$ is the sum of the absolute values of its coefficients. A \defn{cycle} is a chain for which the total incoming and outgoing coefficients agree at each vertex. In particular the \defn{transposition cycle}
	\[
	c_{ab}=\mathcal E_0(ab)-\mathcal E_0(ba)
	\]
	runs around a unit square. The substitution acts on chains by the linear map $\sigma_*$ that sends a step in direction $e_i$ from $p$ to the path of $\sigma(i)$ from $M^\top p$. Indeed, substituting into a prefix with letter counts $p$ changes those counts to $M^\top p$.
	Consequently $\sigma_*^k c_{ab}$ compares the two paths in \eqref{eq:aligned}. Figure~\ref{fig:fibonacci} shows the comparison for the Fibonacci substitution.
	
	\begin{figure}[htbp]
		\centering
		\begin{tikzpicture}[x=1.13cm,y=1.13cm,font=\small,
			first/.style={line width=1.15pt,draw=blue!68!black,line join=round},
			second/.style={line width=1.15pt,draw=orange!70!black,
				dash pattern=on 3.2pt off 2pt,line join=round},
			common/.style={line width=2.0pt,draw=black!72,line join=round}]
			\begin{scope}[shift={(0,.5)}]
				\fill[black!5] (0,0) rectangle (1,1);
				\draw[first] (0,0)--(1,0)--(1,1);
				\draw[second] (0,0)--(0,1)--(1,1);
				\fill (0,0) circle[radius=1.6pt] node[below left] {$0$};
				\fill (1,1) circle[radius=1.6pt];
			\end{scope}
			\draw[-{Stealth[length=2mm]},black!65] (1.48,1)--(2.77,1)
			node[midway,above=2pt,text=black] {$\sigma_*^2$};
			\begin{scope}[shift={(3.45,0)}]
				\draw[step=1,black!15,thin] (0,0) grid (3,2);
				\fill[black!5] (2,1) rectangle (3,2);
				\draw[common] (0,0)--(1,0)--(1,1)--(2,1);
				\draw[first] (2,1)--(3,1)--(3,2);
				\draw[second] (2,1)--(2,2)--(3,2);
				\fill (0,0) circle[radius=1.6pt] node[below left] {$0$};
				\fill (2,1) circle[radius=1.5pt];
				\fill (3,2) circle[radius=1.6pt]
				node[above right,inner sep=2.5pt] {$(3,2)$};
			\end{scope}
			\draw[first] (-.30,-.61)--(.22,-.61)
			node[right=3pt,text=black] {from $ab$};
			\draw[second] (2.05,-.61)--(2.57,-.61)
			node[right=3pt,text=black] {from $ba$};
			\draw[common] (4.43,-.61)--(4.95,-.61)
			node[right=3pt,text=black] {shared edges};
		\end{tikzpicture}
		\caption{For the Fibonacci substitution $a\mapsto ab$, $b\mapsto a$, a horizontal step represents $a$ and a vertical step represents $b$.
			After two substitutions the words are $abaab$ and $ababa$. Their first three edges coincide and cancel when the paths are subtracted.
			The four remaining edges bound the shaded square, so $A_2(a,b)=2$.}
		\label{fig:fibonacci}
	\end{figure}
	
	\begin{introtheorem}[Estimate for transposed letters]\label{th:cycle}
		For an irreducible Pisot substitution there are constants $C<\infty$ and $0<\varepsilon<1$ such that for every pair of distinct letters and every integer $k\ge0$,
		\begin{equation}\label{eq:goal}
			2A_k(a,b)=\|\sigma_*^k c_{ab}\|_1\le C\lambda^{(1-\varepsilon)k}.
		\end{equation}
	\end{introtheorem}
	
	Each of the two words has geometric length $\lambda^k(h_a+h_b)$. Since the individual tile lengths lie between two fixed positive constants, the number $N_k=|\sigma^k(ab)|$ of tiles grows as $\lambda^k$. In particular
	\[
	\limsup_{k\to\infty}\frac{\log(1+A_k(a,b))}{\log N_k}\le 1-\varepsilon .
	\]
	Forgetting the tags leaves an ordinary common subsequence. A related quantity is the \defn{edit diameter} $D_\sigma(n)$, the maximum of $\editfull(u,v)$ over legal words of length $n$. Its \defn{upper edit exponent} is
	\[
	\Gamma(\sigma)=\limsup_{n\to\infty}
	\frac{\log(1+D_\sigma(n))}{\log n}.
	\]
	The companion paper \cite{BPEdit} studies this exponent. For the spectral conclusion we need the positions of the matches.
	
	For an alphabet of at least two letters, choose a legal word $ab$ with $a\ne b$. Repeat it in both directions and translate the resulting tiling by $h_a$. The two tilings read $ab$ and $ba$ on a common period.
	After $k$ substitutions and rescaling to the original period, the total length outside coincident tiles is $O(\lambda^{-\varepsilon k})$ by Theorem~\ref{th:cycle}. It follows that every open interval contains a point where the tilings coincide after sufficiently many substitutions.
	The criterion of Barge, \v{S}timac, and Williams \cite[Theorem~3.1]{BSW2013} then applies because $h_a/(h_a+h_b)$ is irrational. Section~\ref{sec:pisot-final} gives the details and passes from the flow to the shift.
	
	\subsection{How the cycles are found}
	
	The difficulty in Theorem~\ref{th:cycle} is to exhibit cancellation between the two growing paths. We first construct other cycles for which this cancellation is visible. We then show how to express $c_{ab}$ in terms of those cycles.
	
	For the construction, look successively at a tiling, its parent before substitution, the parent of that parent, and so on. Section~\ref{sec:tilings} assigns to each such sequence a point of a compact abelian group. If two sequences have the same point, consider the tilings at which their sequences of parents start. The displacements between endpoints of tiles from these two tilings take only finitely many values in each bounded interval. Section~\ref{sec:matching} uses this fact to compare two collections of tilings. All the tilings under comparison have the same group coordinate. Within each collection, distinct members share no tile, even after further substitutions. We take the collections to have the largest size compatible with these requirements. After repeated substitutions, they carry the same set of tiles on a proportion tending to one of each inflated interval of positive length. Which members provide a given pair of coincident tiles can vary along the line.
	
	In Section~\ref{sec:lattice} we sum the paths in each collection between two places where the collections agree, and subtract the sums. The endpoint contributions cancel, so the result is a cycle. Its surviving edges lie in the region where the collections still disagree. Section~\ref{sec:span} shows that these cycles span the space of all cycles when rational functions are allowed as coefficients. The proof uses the rational independence of the letter frequencies. Finally, in Section~\ref{sec:pisot-final}, the strict increase of geometric length along each path allows us to clear a denominator without losing the estimate.
	
	Unless a further dependence is indicated, constants in estimates may depend on $\sigma$ and the chosen normalization of $h$. We write $u=O(v)$ for a bound $|u|\le C v$ with these dependencies, using the Euclidean norm for vectors.
	
	\subsection{Formal verification}\label{sec:lean}
	
	The proofs of Theorems~\ref{th:pisot} and~\ref{th:cycle}, and of all numbered results in Sections~\ref{sec:psc-setting}--\ref{sec:pisot-final} except Lemma~\ref{le:bsw}, have been formalized in the proof assistant Lean~4 (version 4.24.0, with Mathlib v4.24.0) and checked by its kernel, with no unproved steps. The source code and the record of the verification run are available at
	\begin{center}
		\url{https://github.com/slakov/pisot}
	\end{center}
	(commit \href{https://github.com/slakov/pisot/commit/84f475a9b5fa8d0163fb2604c584fbd2ad70ce65}{\texttt{84f475a}}, verification run \href{https://github.com/slakov/pisot/actions/runs/47060162044}{47060162044}).
	The formal version of Theorem~\ref{th:pisot} asserts pure point spectrum of the shift for its unique invariant probability, and of the tiling flow for the probability $d\nu_\sigma(x)\,ds/\bar h$ of Section~\ref{sec:tilings}, for every positive column $h$ with $Mh=\lambda h$. The formal version of Theorem~\ref{th:cycle} asserts the identity and the bound in \eqref{eq:goal}, with $C$ and $\varepsilon$ chosen before $a$, $b$, and $k$.
	
	The formalization assumes the following standard textbook results and one published theorem, each taken as an axiom in the form in which this paper uses it.
	\begin{enumerate}[label=(\alph*)]
		\item The Perron--Frobenius theorem for irreducible nonnegative matrices, with its period criterion \cite[Theorem~2.2.1 and Section~2.2]{BrouwerHaemers}, used in Lemma~\ref{le:primitive}.
		\item Minimality and unique ergodicity of primitive substitution shifts, and the positivity and eigenvector equation of the letter frequencies \cite[Sections~5.2 and~5.4]{queffelec}.
		\item Kronecker's theorem on the density of linear flows on the torus \cite[Proposition~5.1.3]{HasselblattKatok}, used in Lemma~\ref{le:phase}.
		\item The periodic-tiling criterion of Barge, \v{S}timac, and Williams \cite[Theorem~3.1]{BSW2013}, stated below as Lemma~\ref{le:bsw}.
	\end{enumerate}
	Apart from these, the proofs use only the standard axioms of Lean's foundations. The criterion~(d) enters only the proof of Theorem~\ref{th:pisot}; Theorem~\ref{th:cycle} depends on (a)--(c) alone.
	
	\section{Perron coordinates and letter counts}\label{sec:psc-setting}
	
	For a one-letter alphabet the substitution shift consists of a single point. Its tiling flow is translation on the circle of length $h_1$, whose characters form an eigenbasis. Henceforth fix an irreducible Pisot substitution on $d\ge2$ letters.
	
	\subsection{Tile lengths and frequencies}
	
	\begin{lemma}[Primitivity]\label{le:primitive}
		The incidence matrix $M$ is primitive and invertible over $\Q$. Its Perron eigenvalue is the Pisot root $\lambda$.
	\end{lemma}
	\begin{proof}
		A simultaneous permutation of rows and columns putting $M$ in block triangular form with two nonempty diagonal blocks would factor its characteristic polynomial over $\Q$. Thus $M$ is irreducible as a nonnegative matrix. Its characteristic polynomial is the minimal polynomial of $\lambda$, so its roots are distinct and nonzero. All roots other than $\lambda$ have modulus less than one. In particular $M$ is invertible and has just one eigenvalue of maximal modulus. By the Perron--Frobenius theorem for irreducible nonnegative matrices \cite[Theorem~2.2.1(iii)]{BrouwerHaemers}, the number of eigenvalues of maximal modulus equals the period of $M$. The period is therefore one, and an irreducible matrix of period one is primitive by the period criterion in \cite[Section~2.2]{BrouwerHaemers}. Part~(i) of the same theorem provides the positive column $h$ with $Mh=\lambda h$ used in Section~\ref{sec:intro}.
	\end{proof}
	
	For the invariant probability $\nu_\sigma$ of the substitution shift, the \defn{letter frequency} $f_i$ is the measure of $\{x\in\Omega(\sigma):x_0=i\}$. The column $f=(f_i)_{i=1}^d$ is positive and satisfies $M^\top f=\lambda f$ and $\sum_i f_i=1$ \cite{DurandHostSkau}, \cite[Section~5.4]{queffelec}. The frequencies, and the lengths $h_i$ given by $Mh=\lambda h$, will have different roles in the proof.
	
	\begin{lemma}[Rational independence]\label{le:independent}
		The entries of $h$ are linearly independent over $\Q$. The same holds for the entries of $f$. The substitution shift is \defn{aperiodic}, meaning that it contains no periodic sequence.
	\end{lemma}
	\begin{proof}
		The rational columns $q$ with $h^\top q=0$ form a proper subspace of $\Q^d$ that is invariant under $M^\top$, since $h^\top M^\top=\lambda h^\top$. A nonzero proper invariant subspace would yield a nonconstant proper factor of the characteristic polynomial over $\Q$. This proves the assertion for $h$.
		Interchanging $M$ and $M^\top$ gives the assertion for $f$.
		
		A periodic sequence in this shift would support an invariant probability with rational letter frequencies, obtained by counting letters during one period. Unique ergodicity would then make all entries of $f$ rational.
		Two positive rational numbers are linearly dependent over $\Q$, and $d\ge2$.
	\end{proof}
	
	\subsection{Uniform bounds for letter counts}
	
	Recall that $\ab(w)$ counts the letters of $w$ as a column. Our convention for the incidence matrix gives
	\[
	\ab(\sigma(w))=M^\top\ab(w),
	\qquad H(w)=h^\top\ab(w),
	\qquad H(\sigma(w))=\lambda H(w).
	\]
	Write $h_- = \min_i h_i$ and $h_+ = \max_i h_i$. The \defn{mean tile length} is $\bar h=h^\top f$. The vector $\hat f=f/\bar h$ gives the mean number of tiles of each type per unit of geometric length. In particular $h^\top\hat f=1$. Set
	\[
	E=\ker h^\top, \qquad \Pi z=z-(h^\top z)\hat f .
	\]
	We call $\R\hat f$ the \defn{frequency line} and $E$ the \defn{contracting hyperplane}. The map $\Pi$ projects onto $E$ along the frequency line.
	For a word $w$, the error in approximating its letter counts by $H(w)\hat f$ is exactly $\Pi\ab(w)$.
	
	\begin{lemma}[Contraction]\label{le:contraction}
		There are $C_0<\infty$ and $0<\theta<1$, depending only on $\sigma$ and $h$, such that $\|(M^\top)^j\Pi\|\le C_0\theta^j$ for $j\ge0$.
		Here and below we use the Euclidean norm and its induced operator norm.
	\end{lemma}
	\begin{proof}
		Both $E$ and $\R\hat f$ are invariant under $M^\top$, so $\Pi$ commutes with $M^\top$. The eigenvalue on $\R\hat f$ is $\lambda$. On $E$, the eigenvalues are precisely the remaining roots of the characteristic polynomial. Choose $\theta<1$ larger than all their moduli. The roots are distinct, so diagonalizing $M^\top$ over $\mathbb C$ gives the estimate.
	\end{proof}
	
	The next lemma gives a uniform \defn{balance bound}, meaning here that the deviation of the letter counts from their frequency prediction stays bounded independently of the word length.
	
	\begin{lemma}[Balance]\label{le:balance}
		There is $C<\infty$, depending only on $\sigma$ and $h$, such that every legal word $w$ satisfies
		\[
		\|\ab(w)-H(w)\hat f\|\le C,\qquad
		\bigl\|\ab(w)-|w|f\bigr\|\le C,\qquad
		\bigl|H(w)-\bar h\,|w|\bigr|\le C.
		\]
	\end{lemma}
	\begin{proof}
		First consider a prefix $v$ of $\sigma^m(a)$ with $m\ge1$. Since $\sigma^m(a)$ is obtained by substituting each letter of $\sigma^{m-1}(a)$, the prefix $v$ consists of complete letter images followed by a proper prefix of the next image, if there is one. The complete images form $\sigma(u)$ for a prefix $u$ of $\sigma^{m-1}(a)$. Repeating this observation gives
		\[
		\ab(v)=\sum_{j=0}^{m}(M^\top)^j q_j .
		\]
		Each $q_j$ counts a prefix of a letter image, is zero, or is one of the standard basis vectors $e_1,\ldots,e_d$. Thus all the $q_j$ belong to one finite set, independent of $a$, $v$, and $m$. By Lemma~\ref{le:contraction}, applying $\Pi$ bounds the resulting sum by a convergent geometric series. A legal word occurs in some $\sigma^m(a)$, and its letter counts are the difference of the counts of two prefixes.
		This proves the first bound.
		
		Now sum the coordinates in $\ab(w)=H(w)\hat f+\Pi\ab(w)$. The two sums on the left and in the first term on the right are $|w|$ and $H(w)/\bar h$, respectively. This gives the length bound. Substituting it into the same vector identity gives the bound relative to $|w|f$.
	\end{proof}
	
	\section{Tilings, hierarchies, and phases}\label{sec:tilings}
	
	We will compare several tilings drawn on the same line. A real translation can move their vertices by an arbitrarily small amount. The construction below associates a point of a compact group to each tiling equipped with a choice of ancestors. When two such points agree, the offsets between nearby vertices come from a fixed finite set. This finiteness will allow exact agreement of tiles to pass from a limit back to approximating tilings.
	
	\subsection{Tilings and their ancestors}
	
	For a tiling $P$ obtained from $x\in\Omega(\sigma)$, write $t_i$ for the \defn{start} of the tile of label $x_i$. This tile has \defn{support} $[t_i,t_{i+1})$, where $t_{i+1}-t_i=h_{x_i}$. The $t_i$ are the \defn{vertices} of $P$. Our half-open convention assigns each vertex to the tile on its right.
	For vertices $v\le w$ of $P$, let $P[v,w)$ denote the word read from $v$ to $w$, with $P[v,v)$ the empty word. Thus $H(P[v,w))=w-v$.
	
	A \defn{patch} is a finite collection of tiles from a tiling. Two tilings \defn{agree on an interval} if the tiles meeting the interval are identical in the two tilings. They \defn{share a tile} if a tile with the same start and label belongs to both. Write $P-t$ for the tiling obtained by subtracting $t$ from every vertex of $P$.
	
	The tiling space $\mathcal X_\sigma$ is the \defn{suspension} of the shift with \defn{roof function} $x\mapsto h_{x_0}$. Concretely, it is the quotient of $\Omega(\sigma)\times\R$ by the identifications
	\[
	(x,s+h_{x_0})\sim_h(Tx,s).
	\]
	The representative $(x,s)$ with $0\le s<h_{x_0}$ describes the tiling in which the tile of label $x_0$ starts at $-s$. Translation of tilings is the flow $S_t[x,s]=[x,s+t]$. Its invariant probability is $d\nu_\sigma(x)\,ds/\bar h$ on these representatives, by the standard invariant-measure formula for a suspension. In particular this probability is unique, since $\nu_\sigma$ is unique.
	
	The suspension is compact and metrizable. In tiling terms, $P_n\to P$ if the tilings agree on intervals about zero increasing to the line after translations tending to zero. The flow is minimal because every legal word occurs in every $x\in\Omega(\sigma)$ and the flow can bring each such occurrence to each position of its first tile. An interval of length $R$ meets at most $2+R/h_-$ tiles. Their labels determine their relative positions. This gives \defn{finite local complexity}, meaning that the patches seen on intervals of a fixed length take finitely many forms up to translation. A nonzero period of a tiling would translate its ordered vertices by a fixed nonzero number of indices while preserving their labels.
	Lemma~\ref{le:independent} rules this out.
	
	The \defn{inflation and subdivision} map $\infl$ acts on a tile of label $a$ starting at $p$ as follows. Enlarge its support by the factor $\lambda$ about the origin and fill the enlarged interval, from left to right, with the tiles spelling $\sigma(a)$. Their lengths sum to $\lambda h_a$. We call these tiles the \defn{children} of the original tile and the tiles after $k$ iterations its \defn{descendants of generation $k$}. Applying this rule to each tile defines $\infl$ on patches and tilings.
	
	\begin{lemma}[Existence of parents]\label{le:parents}
		The map $\infl$ is a continuous surjection from $\mathcal X_\sigma$ onto itself, and $\infl(P-t)=\infl P-\lambda t$.
	\end{lemma}
	\begin{proof}
		Every finite word in $\infl P$ occurs in $\sigma(w)$ for a legal word $w$, so it occurs in an iterate of a letter. Thus $\infl P\in\mathcal X_\sigma$.
		Agreement on a long interval implies agreement of the inflated tilings on the enlarged interval, and translating the original tiles by $-t$ translates their children by $-\lambda t$. This proves the identity and continuity.
		The image is compact, nonempty, and invariant under all translations. By minimality it is the entire tiling space.
	\end{proof}
	
	A \defn{hierarchy} is a sequence $\mathbf P=(P^{(0)},P^{(-1)},\ldots)$ of tilings such that $\infl P^{(-j-1)}=P^{(-j)}$ for every $j\ge0$.
	We call $P^{(0)}$ the \defn{ground tiling} and $P^{(-1)}$ its chosen \defn{parent}. Lemma~\ref{le:parents} lets us continue choosing parents indefinitely. The space $\widehat{\mathcal X}_\sigma$ of hierarchies is compact, since the defining relations are closed in the countable product of compact tiling spaces. Translation and inflation on this space are given by
	\begin{align*}
		\mathbf P-t&=(P^{(0)}-t, P^{(-1)}-t/\lambda,P^{(-2)}-t/\lambda^2,\ldots),\\
		\widehat\infl\mathbf P&=(\infl P^{(0)},P^{(0)},P^{(-1)},\ldots).
	\end{align*}
	The factor $\lambda^{-j}$ in the first line makes translation compatible with the parent relations. The second map is a homeomorphism, since deleting the first coordinate gives its inverse.
	
	\subsection{A coordinate at a vertex}
	
	Fix a vertex $v$ of $P^{(0)}$. For $j\ge0$, take the tile of $P^{(-j)}$ that contains $\lambda^{-j}v$ and inflate it $j$ times. The resulting patch in $P^{(0)}$ is the \defn{level-$j$ supertile at $v$}. Its start $s_j$ is a ground vertex with $s_j\le v$. These patches are nested and $s_0=v$.
	The column
	\[
	z_j(\mathbf P,v)=\ab(P^{(0)}[s_j,v))
	\]
	counts the ground tiles between the start of this supertile and the marked vertex, as in Figure~\ref{fig:supertiles}.
	
	\begin{figure}[htbp]
		\centering
		\begin{tikzpicture}[x=1.38cm,y=.82cm,font=\small,
			normal tile/.style={draw=black!55,fill=black!3,line width=.45pt},
			chosen tile/.style={draw=blue!70!black,fill=blue!11,line width=.8pt}]
			\node[anchor=east] at (-.13,0) {level $0$};
			\node[anchor=east] at (-.13,1) {level $1$};
			\node[anchor=east] at (-.13,2) {level $2$};
			\node[anchor=east] at (-.13,3) {level $3$};
			\path[chosen tile] (0,2.76) rectangle (6.8541,3.24);
			\node at (3.4271,3) {$\sigma^3(a)$};
			\path[normal tile] (0,1.76) rectangle (4.2361,2.24);
			\node at (2.118,2) {$\sigma^2(a)$};
			\path[chosen tile] (4.2361,1.76) rectangle (6.8541,2.24);
			\node at (5.5451,2) {$\sigma^2(b)$};
			\path[normal tile] (0,0.76) rectangle (2.618,1.24);
			\node at (1.309,1) {$\sigma(a)$};
			\path[normal tile] (2.618,0.76) rectangle (4.2361,1.24);
			\node at (3.4271,1) {$\sigma(b)$};
			\path[chosen tile] (4.2361,0.76) rectangle (6.8541,1.24);
			\node at (5.5451,1) {$\sigma(a)$};
			\path[normal tile] (0,-0.24) rectangle (1.618,0.24);
			\node at (0.809,0) {$a$};
			\path[normal tile] (1.618,-0.24) rectangle (2.618,0.24);
			\node at (2.118,0) {$b$};
			\path[normal tile] (2.618,-0.24) rectangle (4.2361,0.24);
			\node at (3.4271,0) {$a$};
			\path[normal tile] (4.2361,-0.24) rectangle (5.8541,0.24);
			\node at (5.0451,0) {$a$};
			\path[chosen tile] (5.8541,-0.24) rectangle (6.8541,0.24);
			\node at (6.3541,0) {$b$};
			\draw[blue!65!black,densely dotted] (5.8541,0.24)--(5.8541,0.76);
			\draw[blue!65!black,densely dotted] (5.8541,1.24)--(5.8541,1.76);
			\draw[blue!65!black,densely dotted] (5.8541,2.24)--(5.8541,2.76);
			\draw[black!65] (0,-.24)--(0,-.36);
			\node[below=1pt] at (0,-.36) {$s_3$};
			\draw[black!65] (4.2361,-.24)--(4.2361,-.36);
			\node[below=1pt] at (4.2361,-.36) {$s_1=s_2$};
			\draw[black!65] (5.8541,-.24)--(5.8541,-.36);
			\node[below=1pt] at (5.8541,-.36) {$v=s_0$};
		\end{tikzpicture}
		\caption{Nested supertiles in the Fibonacci patch $\sigma^3(a)=abaab$, with tile lengths $h_a=(1+\sqrt{5})/2$ and $h_b=1$.
			The vertex $v$ starts the final $b$. The blue interval on each row is the supertile containing $v$ at that level. The word from $s_j$ to $v$ is empty at level zero, equals $a$ at levels one and two, and equals $abaa$ at level three. Its letter counts are therefore $z_0=(0,0)$, $z_1=z_2=(1,0)$, and $z_3=(3,1)$, in $(a,b)$ coordinates.}
		\label{fig:supertiles}
	\end{figure}
	
	\begin{lemma}[The transverse coordinate]\label{le:transverse}
		The \defn{transverse coordinate}
		\[
		\beta(\mathbf P,v)=\lim_{j\to\infty}\Pi z_j(\mathbf P,v)
		\]
		is well defined as an element of $E$. There is $C_1<\infty$, depending only on $\sigma$ and $h$, such that $\|\beta(\mathbf P,v)-\Pi z_j(\mathbf P,v)\|\le C_1\theta^j$.
		In particular $\|\beta(\mathbf P,v)\|\le C_1$.
	\end{lemma}
	\begin{proof}
		In passing from level $j$ to level $j+1$, we add the part of the larger supertile preceding $s_j$. At level $-(j+1)$, let $a$ label the tile that contains $\lambda^{-j-1}v$. Its children at level $-j$ spell $\sigma(a)$.
		The children before the one containing $\lambda^{-j}v$ spell a proper prefix $p$ of $\sigma(a)$. Consequently the new ground word $P^{(0)}[s_{j+1},s_j)$ is $\sigma^j(p)$.
		Its letter counts are $(M^\top)^j\ab(p)$. There are finitely many such prefixes, so Lemma~\ref{le:contraction} bounds each projected increment by $C\theta^j$.
		Summing the tail proves the estimate. Taking $j=0$ gives the uniform bound since $z_0=0$.
	\end{proof}
	
	\begin{lemma}[Changing the vertex]\label{le:vertex-change}
		For two vertices $v<w$ of $P^{(0)}$,
		\[
		\beta(\mathbf P,w)-\beta(\mathbf P,v)=\Pi\ab(P^{(0)}[v,w)).
		\]
	\end{lemma}
	\begin{proof}
		Choose $j$ with $\lambda^j h_->w-v$. The level-$j$ supertiles at $v$ and $w$ then coincide or are consecutive. If they coincide, the two counts $z_j(\mathbf P,w)$ and $z_j(\mathbf P,v)$ use the same start. Their difference is $\ab(P^{(0)}[v,w))$. If the supertiles are consecutive, the corresponding difference uses the start of the second in place of the start of the first. It equals $\ab(P^{(0)}[v,w))-(M^\top)^je_a$, where $a$ is the label of the parent tile defining the first supertile at level $-j$.
		After applying $\Pi$ the extra term tends to zero by Lemma~\ref{le:contraction}. Pass to the limit in the two counts.
	\end{proof}
	
	Let $\mathbb T^d=\R^d/\Z^d$ be the $d$-dimensional torus. Define the \defn{torus phase} $\Psi_0(\mathbf P)$ by taking the class of $\beta(\mathbf P,v)+v\hat f$ in $\mathbb T^d$. This definition gives the same class at every vertex. Indeed, if $q=\ab(P^{(0)}[v,w))$, then $w-v=h^\top q$. Lemma~\ref{le:vertex-change} shows that changing from $v$ to $w$ adds $\Pi q+(h^\top q)\hat f=q$, an integer vector.
	
	\begin{lemma}[The torus phase under translation and inflation]\label{le:torus-phase}
		The map $\Psi_0$ is continuous and satisfies
		\[
		\Psi_0(\mathbf P-t)=\Psi_0(\mathbf P)-t\hat f,\qquad
		\Psi_0(\widehat\infl\mathbf P)=M^\top\Psi_0(\mathbf P).
		\]
	\end{lemma}
	\begin{proof}
		Translating a hierarchy by $-t$ moves every ground supertile and its marked vertex by $-t$, preserving all prefix counts. This gives the first identity.
		The level-$(j+1)$ supertile of $\widehat\infl\mathbf P$ at $\lambda v$ is the inflation of the level-$j$ supertile at $v$. Its prefix count is therefore $M^\top z_j(\mathbf P,v)$. Apply $\Pi$, let $j\to\infty$, and use $M^\top\hat f=\lambda\hat f$ to obtain the second identity.
		
		For continuity, take $\mathbf P_n\to\mathbf P$, fix $j\ge0$ and a ground vertex $v$ of $P^{(0)}$, and let $\tau$ be the tile of $P^{(-j)}$ that contains $\lambda^{-j}v$. Convergence at level $-j$ gives numbers $t_n\to0$ such that $P_n^{(-j)}$ contains the translated tile $\tau-t_n$ for all large $n$. The tile of $P_n^{(-j)}$ that contains the fixed point $\lambda^{-j}v$ may be a different tile, because this point can lie at or near an endpoint of $\tau$. We therefore move the marked point together with its ancestor tile and put $v_n=v-\lambda^jt_n$, so that $\lambda^{-j}v_n\in\tau-t_n$. By Lemma~\ref{le:parents}, $j$ inflations turn $\tau-t_n$ into the patch $\infl^j\tau-\lambda^jt_n$ of $P_n^{(0)}$.
		This patch is the level-$j$ supertile of $\mathbf P_n$ at $v_n$, the point $v_n$ is one of its vertices, and $z_j(\mathbf P_n,v_n)=z_j(\mathbf P,v)$.
		Since $j$ is fixed, $v_n\to v$. The torus phase does not depend on the vertex at which it is computed, so we may compute $\Psi_0(\mathbf P_n)$ at the moving vertex $v_n$. Using the Euclidean quotient metric on the torus and the bound of Lemma~\ref{le:transverse} at $(\mathbf P_n,v_n)$ and at $(\mathbf P,v)$ gives
		\[
		\limsup_{n\to\infty}
		\operatorname{dist}\bigl(\Psi_0(\mathbf P_n),\Psi_0(\mathbf P)\bigr)
		\le 2C_1\theta^j .
		\]
		The constant $C_1$ does not depend on the hierarchy, so we may let $j\to\infty$.
	\end{proof}
	
	\subsection{The phase of a hierarchy}
	
	We record the torus phase at each parent level. This retains the information needed to apply inflation both forward and backward. Since $M^\top$ has integer entries it acts on $\mathbb T^d$. Its \defn{solenoid} is the compact abelian group
	\[
	\Sol=\{(y_0,y_1,\ldots)\in(\mathbb T^d)^{\{0,1,\ldots\}}:
	M^\top y_{j+1}=y_j\text{ for }j\ge0\}
	\]
	with coordinatewise addition and the product topology. By Lemma~\ref{le:torus-phase}, the \defn{phase} of a hierarchy,
	\[
	\Psi(\mathbf P)=
	\bigl(\Psi_0(\mathbf P),\Psi_0(\widehat\infl^{-1}\mathbf P),
	\Psi_0(\widehat\infl^{-2}\mathbf P),\ldots\bigr),
	\]
	belongs to $\Sol$. For $t\in\R$ and $y\in\Sol$ put
	\[
	\flowline(t)=(t\hat f,t\hat f/\lambda,t\hat f/\lambda^2,\ldots),
	\qquad \widehat M y=(M^\top y_0,y_0,y_1,\ldots),
	\]
	where real vectors are read modulo $\Z^d$. Thus $\flowline$ is a continuous homomorphism into $\Sol$ and $\widehat M$ is an automorphism, with inverse given by deleting the first coordinate.
	
	\begin{lemma}[Phase map]\label{le:phase}
		The map $\Psi$ is continuous and onto $\Sol$. Translation and inflation satisfy
		\[
		\Psi(\mathbf P-t)=\Psi(\mathbf P)-\flowline(t),\qquad
		\Psi(\widehat\infl\mathbf P)=\widehat M\Psi(\mathbf P).
		\]
		The flow $y\mapsto y-\flowline(t)$ on $\Sol$ is minimal.
	\end{lemma}
	\begin{proof}
		Continuity and both identities follow coordinate by coordinate from Lemma~\ref{le:torus-phase}. In the $j$th coordinate a translation of the ground tiling by $-t$ acts by translation of the parent tiling by $-t/\lambda^j$.
		
		Consider a nonempty basic open set of $\Sol$. It prescribes open conditions on finitely many coordinates. If $j$ is the largest coordinate involved, each earlier coordinate satisfies $y_i=(M^\top)^{j-i}y_j$. Thus the basic open set has the form $\{y:y_j\in U\}$ for a nonempty open set $U\subset\mathbb T^d$. By Lemma~\ref{le:independent}, the entries of $\hat f$ are rationally independent. Kronecker's theorem for linear flows on the torus, in its continuous-time form \cite[Proposition~5.1.3]{HasselblattKatok}, implies that the line $t\mapsto y_j-t\hat f/\lambda^j$ is dense in $\mathbb T^d$. Every orbit therefore meets the chosen open set. The image of $\Psi$ is compact, nonempty, and invariant under this minimal flow, so it is all of $\Sol$.
	\end{proof}
	
	\subsection{Vertex offsets}
	
	Within one tiling, distances between vertices are integer combinations of the tile lengths. Equality of phases gives the same conclusion for vertices chosen from two different tilings. The additional bound on the integer coefficients is essential since $h^\top\Z^d$ itself is dense in the line.
	
	\begin{lemma}[Tilings with the same phase]\label{le:samephase}
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item Suppose $\Psi_0(\mathbf P)=\Psi_0(\mathbf Q)$, and take vertices $v$ of $P^{(0)}$ and $w$ of $Q^{(0)}$. There is a unique $z\in\Z^d$ such that $h^\top z=v-w$. It satisfies $\|z-(v-w)\hat f\|\le 2C_1$. For each $R>0$ all offsets $v-w$ with $|v-w|\le R$ therefore lie in a finite set $\mathcal F_R$ depending only on $R$, $\sigma$, and $h$.
			\item Let $\mathbf P_n\to\mathbf P$ and $\mathbf Q_n\to\mathbf Q$, with $\Psi(\mathbf P_n)=\Psi(\mathbf Q_n)$ for every $n$. Fix $k\in\Z$.
			If the ground tilings of $\widehat\infl^k\mathbf P$ and $\widehat\infl^k\mathbf Q$ share a tile starting at $p$, then the corresponding tilings of the $n$th pair share a tile of the same label starting at $p_n\to p$ for all sufficiently large $n$.
		\end{enumerate}
	\end{lemma}
	\begin{proof}
		(i) Equality of the two torus phases says that the difference of their representatives
		\[
		z=\beta(\mathbf P,v)-\beta(\mathbf Q,w)+(v-w)\hat f
		\]
		belongs to $\Z^d$. The first two terms lie in $E$, and $h^\top\hat f=1$, so $h^\top z=v-w$. Rational independence of the entries of $h$ gives uniqueness, and Lemma~\ref{le:transverse} gives the bound. In particular we may take
		\[
		\mathcal F_R=\{h^\top z:z\in\Z^d,\ |h^\top z|\le R,\ 
		\|z\|\le 2C_1+R\|\hat f\|\}.
		\]
		
		(ii) The homeomorphism $\widehat\infl^k$ preserves equality of phases by Lemma~\ref{le:phase}. Applying it to both sequences reduces the proof to $k=0$. Since the two limiting tilings share a tile starting at $p$, the approximating tilings contain tiles of its label with starts $p_n\to p$ and $q_n\to p$, respectively. For large $n$, their difference lies in $\mathcal F_1$ by (i). A sequence in this finite set that tends to zero eventually equals zero. Thus the starts agree exactly.
	\end{proof}
	
	\section{Matching families of tilings}\label{sec:matching}
	
	Two hierarchies are \defn{totally disjoint} if their ground tilings share no tile after $k$ inflations, for every integer $k\geq 0$. A shared tile gives shared children. Thus total disjointness also rules out a shared tile at a negative level. It is preserved by inflating, by taking parents in the hierarchies, and by translating both hierarchies by the same amount.
	
	How many pairwise totally disjoint hierarchies can have the same phase?
	Take a finite collection of size $s$ and look at the tiles covering a point $x$ in the interior of a tile of every ground tiling. These $s$ tiles are distinct.
	Their starts lie in $(x-h_+,x]$, so their offsets from the first start belong to the finite set $\mathcal F_{h_+}$ of Lemma~\ref{le:samephase}(i).
	A start and a label determine a tile. Hence $s\leq d\,\#\mathcal F_{h_+}$.
	
	We call the largest such $s$, taken over all phases, the \defn{rank} $r$.
	A single hierarchy shows that $r\geq1$. A \defn{family} is an ordered $r$-tuple $\mathbf F=(\mathbf F_1,\ldots,\mathbf F_r)$ of pairwise totally disjoint hierarchies with the same phase. Write $\Psi(\mathbf F)$ for this phase and $\mathcal Y$ for the space of families, with the product topology.
	Operations on a family act on each of its members.
	
	\begin{lemma}[Families over each phase]\label{le:families}
		The space $\mathcal Y$ is compact and invariant under translations and under both $\widehat\infl$ and its inverse. Every point of $\Sol$ is the phase of a family.
	\end{lemma}
	\begin{proof}
		Consider the space of all $r$-tuples with a common phase. Continuity of $\Psi$ makes this a closed subset of the compact product of hierarchy spaces.
		Within this subset, the condition that two specified members share a tile after $k$ inflations is open by Lemma~\ref{le:samephase}(ii). Its complement is closed. Intersect these complements over the pairs of members and $k\geq0$ to obtain $\mathcal Y$. The invariance follows from total disjointness and the equivariance of $\Psi$. Therefore $\Psi(\mathcal Y)$ is nonempty, compact, and invariant under the translation flow on $\Sol$. Minimality of that flow, proved in Lemma~\ref{le:phase}, gives $\Psi(\mathcal Y)=\Sol$.
	\end{proof}
	
	\subsection{Comparing two families on an interval}
	
	Fix families $\mathbf F$ and $\mathbf G$ with the same phase. Call their $2r$ ground tilings the \defn{rows}. The combined vertex sets of the rows divide the line into open intervals, the \defn{cells}. Exactly one tile of each row covers a given cell $c$. The $r$ covering tiles from $\mathbf F$ are distinct, as are those from $\mathbf G$. Call $c$ \defn{matched} if the two sets of covering tiles are equal, with both labels and positions taken into account. Call every other cell \defn{unmatched}. A row can have different partners on different matched cells, as Figure~\ref{fig:cells} illustrates.
	
	\begin{figure}[htbp]
		\centering
		\begin{tikzpicture}[x=.94cm,y=.78cm,font=\small,
			type a/.style={fill=blue!12},
			type b/.style={fill=orange!20},
			type c/.style={fill=teal!14}]
			\node[anchor=east] at (-.13,2.8) {$\mathbf F_1$};
			\path[type a,draw=black!65,line width=.45pt] (0,2.55) rectangle (1,3.05);
			\node at (0.5,2.8) {$a$};
			\path[type b,draw=black!65,line width=.45pt] (1,2.55) rectangle (2.4142,3.05);
			\node at (1.7071,2.8) {$b$};
			\path[type c,draw=black!65,line width=.45pt] (2.4142,2.55) rectangle (4.1463,3.05);
			\node at (3.2802,2.8) {$c$};
			\path[type a,draw=black!65,line width=.45pt] (4.1463,2.55) rectangle (5.1463,3.05);
			\node at (4.6463,2.8) {$a$};
			\path[type b,draw=black!65,line width=.45pt] (5.1463,2.55) rectangle (6.5605,3.05);
			\node at (5.8534,2.8) {$b$};
			\path[type c,draw=black!65,line width=.45pt] (6.5605,2.55) rectangle (8.2925,3.05);
			\node at (7.4265,2.8) {$c$};
			\path[type a,draw=black!65,line width=.45pt] (8.2925,2.55) rectangle (9.2925,3.05);
			\node at (8.7925,2.8) {$a$};
			\path[type b,draw=black!65,line width=.45pt] (9.2925,2.55) rectangle (10.7067,3.05);
			\node at (9.9996,2.8) {$b$};
			\path[type c,draw=black!65,line width=.45pt] (10.7067,2.55) rectangle (12.4388,3.05);
			\node at (11.5728,2.8) {$c$};
			\node[anchor=east] at (-.13,2.12) {$\mathbf F_2$};
			\path[type c,draw=black!65,line width=.45pt] (0,1.87) rectangle (1.7321,2.37);
			\node at (0.866,2.12) {$c$};
			\path[type b,draw=black!65,line width=.45pt] (1.7321,1.87) rectangle (3.1463,2.37);
			\node at (2.4392,2.12) {$b$};
			\path[type a,draw=black!65,line width=.45pt] (3.1463,1.87) rectangle (4.1463,2.37);
			\node at (3.6463,2.12) {$a$};
			\path[type c,draw=black!65,line width=.45pt] (4.1463,1.87) rectangle (5.8783,2.37);
			\node at (5.0123,2.12) {$c$};
			\path[type b,draw=black!65,line width=.45pt] (5.8783,1.87) rectangle (7.2925,2.37);
			\node at (6.5854,2.12) {$b$};
			\path[type a,draw=black!65,line width=.45pt] (7.2925,1.87) rectangle (8.2925,2.37);
			\node at (7.7925,2.12) {$a$};
			\path[type c,draw=black!65,line width=.45pt] (8.2925,1.87) rectangle (10.0246,2.37);
			\node at (9.1586,2.12) {$c$};
			\path[type b,draw=black!65,line width=.45pt] (10.0246,1.87) rectangle (11.4388,2.37);
			\node at (10.7317,2.12) {$b$};
			\path[type a,draw=black!65,line width=.45pt] (11.4388,1.87) rectangle (12.4388,2.37);
			\node at (11.9388,2.12) {$a$};
			\node[anchor=east] at (-.13,1.16) {$\mathbf G_1$};
			\path[type a,draw=black!65,line width=.45pt] (0,0.91) rectangle (1,1.41);
			\node at (0.5,1.16) {$a$};
			\path[type b,draw=black!65,line width=.45pt] (1,0.91) rectangle (2.4142,1.41);
			\node at (1.7071,1.16) {$b$};
			\path[type c,draw=black!65,line width=.45pt] (2.4142,0.91) rectangle (4.1463,1.41);
			\node at (3.2802,1.16) {$c$};
			\path[type b,draw=black!65,line width=.45pt] (4.1463,0.91) rectangle (5.5605,1.41);
			\node at (4.8534,1.16) {$b$};
			\path[type c,draw=black!65,line width=.45pt] (5.5605,0.91) rectangle (7.2925,1.41);
			\node at (6.4265,1.16) {$c$};
			\path[type a,draw=black!65,line width=.45pt] (7.2925,0.91) rectangle (8.2925,1.41);
			\node at (7.7925,1.16) {$a$};
			\path[type c,draw=black!65,line width=.45pt] (8.2925,0.91) rectangle (10.0246,1.41);
			\node at (9.1586,1.16) {$c$};
			\path[type b,draw=black!65,line width=.45pt] (10.0246,0.91) rectangle (11.4388,1.41);
			\node at (10.7317,1.16) {$b$};
			\path[type a,draw=black!65,line width=.45pt] (11.4388,0.91) rectangle (12.4388,1.41);
			\node at (11.9388,1.16) {$a$};
			\node[anchor=east] at (-.13,0.48) {$\mathbf G_2$};
			\path[type c,draw=black!65,line width=.45pt] (0,0.23) rectangle (1.7321,0.73);
			\node at (0.866,0.48) {$c$};
			\path[type b,draw=black!65,line width=.45pt] (1.7321,0.23) rectangle (3.1463,0.73);
			\node at (2.4392,0.48) {$b$};
			\path[type a,draw=black!65,line width=.45pt] (3.1463,0.23) rectangle (4.1463,0.73);
			\node at (3.6463,0.48) {$a$};
			\path[type a,draw=black!65,line width=.45pt] (4.1463,0.23) rectangle (5.1463,0.73);
			\node at (4.6463,0.48) {$a$};
			\path[type c,draw=black!65,line width=.45pt] (5.1463,0.23) rectangle (6.8783,0.73);
			\node at (6.0123,0.48) {$c$};
			\path[type b,draw=black!65,line width=.45pt] (6.8783,0.23) rectangle (8.2925,0.73);
			\node at (7.5854,0.48) {$b$};
			\path[type a,draw=black!65,line width=.45pt] (8.2925,0.23) rectangle (9.2925,0.73);
			\node at (8.7925,0.48) {$a$};
			\path[type b,draw=black!65,line width=.45pt] (9.2925,0.23) rectangle (10.7067,0.73);
			\node at (9.9996,0.48) {$b$};
			\path[type c,draw=black!65,line width=.45pt] (10.7067,0.23) rectangle (12.4388,0.73);
			\node at (11.5728,0.48) {$c$};
			\draw[black!55,densely dotted] (4.1463,-.23)--(4.1463,3.1);
			\draw[black!55,densely dotted] (8.2925,-.23)--(8.2925,3.1);
			\path[fill=blue!16] (0,-.45) rectangle (4.1463,-.22);
			\path[fill=orange!28] (4.1463,-.45) rectangle (8.2925,-.22);
			\path[fill=blue!16] (8.2925,-.45) rectangle (12.4388,-.22);
			\draw[black!55,line width=.4pt] (0,-.45) rectangle (12.4388,-.22);
			\draw[black!55,line width=.4pt] (0,-.45)--(0,-.22);
			\draw[black!55,line width=.4pt] (1,-.45)--(1,-.22);
			\draw[black!55,line width=.4pt] (1.7321,-.45)--(1.7321,-.22);
			\draw[black!55,line width=.4pt] (2.4142,-.45)--(2.4142,-.22);
			\draw[black!55,line width=.4pt] (3.1463,-.45)--(3.1463,-.22);
			\draw[black!55,line width=.4pt] (4.1463,-.45)--(4.1463,-.22);
			\draw[black!55,line width=.4pt] (5.1463,-.45)--(5.1463,-.22);
			\draw[black!55,line width=.4pt] (5.8783,-.45)--(5.8783,-.22);
			\draw[black!55,line width=.4pt] (6.5605,-.45)--(6.5605,-.22);
			\draw[black!55,line width=.4pt] (7.2925,-.45)--(7.2925,-.22);
			\draw[black!55,line width=.4pt] (8.2925,-.45)--(8.2925,-.22);
			\draw[black!55,line width=.4pt] (9.2925,-.45)--(9.2925,-.22);
			\draw[black!55,line width=.4pt] (10.0246,-.45)--(10.0246,-.22);
			\draw[black!55,line width=.4pt] (10.7067,-.45)--(10.7067,-.22);
			\draw[black!55,line width=.4pt] (11.4388,-.45)--(11.4388,-.22);
			\draw[black!55,line width=.4pt] (5.5605,-.45)--(5.5605,-.22);
			\draw[black!55,line width=.4pt] (6.8783,-.45)--(6.8783,-.22);
			\node[anchor=east] at (-.13,-.335) {cells};
			\node[below=2pt] at (2.0731,-.45) {matched};
			\node[below=2pt] at (6.2194,-.45) {unmatched};
			\node[below=2pt] at (10.3657,-.45) {matched};
		\end{tikzpicture}
		\caption{Four finite rows illustrating the matching rule for $r=2$.
			The strip marks the cells bounded by vertices of the four rows.
			On the left, $\mathbf F_1$ agrees with $\mathbf G_1$ and $\mathbf F_2$ with $\mathbf G_2$. On the right the partners are exchanged.
			The two families share the $a$-tiles at the ends of the middle block.
			On each middle cell at least one covering tile differs between the families.}
		\label{fig:cells}
	\end{figure}
	
	The \defn{configuration} of a cell records its length and, for each of the $2r$ rows in order, the label of its covering tile and the offset of the tile start from the left endpoint of the cell. This record contains all the information needed to subdivide the cell under inflation.
	
	\begin{lemma}[Finitely many cell configurations]\label{le:celltypes}
		Put $b_+=h_+$. There is $b_->0$, depending only on $\sigma$ and $h$, such that every cell has length in $[b_-,b_+]$. Only finitely many configurations occur among all pairs of families with a common phase. For each $k\geq0$, the cells after $k$ inflations subdivide $\lambda^kc$ up to their endpoints. Their configurations are determined by the original configuration of $c$ and by $k$.
		If $c$ is matched, every cell in this subdivision is matched.
	\end{lemma}
	\begin{proof}
		A cell has length at most $h_+$ since it lies in a single tile of each row.
		Its length is the difference of two vertices, so it belongs to $\mathcal F_{h_+}$. The least positive element of this finite set gives $b_-$.
		Every recorded start relative to the left endpoint also lies in $\mathcal F_{h_+}$, and there are only $d$ possible labels.
		
		Under inflation the endpoints of $c$ remain vertices after scaling. All tiles that meet the interior of $\lambda^kc$ arise by substituting the recorded covering tiles $k$ times. Their positions relative to the scaled left endpoint are determined by the record. Equal covering tiles in a matched pair of rows have identical subdivisions.
	\end{proof}
	
	\subsection{Where maximality enters}
	
	Two rows \defn{eventually agree near} $x$ if for some $k\geq0$ their $k$th inflations have the same labeled tiles on a neighborhood of $\lambda^kx$. We index the rows by $1,\ldots,2r$, and denote by $U_{ij}$ the set of points near which rows $i$ and $j$ eventually agree. This set is open. Agreement at depth $k$ persists at each larger depth, since equal tiles have equal children.
	
	\begin{lemma}[Agreement classes]\label{le:agreementclasses}
		Each cell contains a nonempty open interval $J$ such that every $U_{ij}$ contains $J$ or misses it. On this interval, declaring $i\sim j$ when $J\subset U_{ij}$ partitions the rows into \defn{agreement classes}. Each class contains at most one row from each family.
	\end{lemma}
	\begin{proof}
		The boundary of each $U_{ij}$ is closed and nowhere dense. Remove these finitely many boundaries from the cell and choose a nonempty open interval $J$ in what remains. Its connectedness gives the stated alternative for every $U_{ij}$.
		
		The relation is reflexive and symmetric. For transitivity, take $i\sim j$, $j\sim l$, and fix $x\in J$. Use the larger of the two agreement depths at $x$ and intersect the corresponding neighborhoods. Rows $i$ and $l$ agree near $x$ at that depth. This holds throughout $J$, giving $i\sim l$.
		By total disjointness, two rows from the same family cannot agree on an open interval after inflation.
	\end{proof}
	
	\begin{lemma}[Local pairing of the rows]\label{le:localpair}
		On each interval $J$ of Lemma~\ref{le:agreementclasses}, every agreement class contains one row from $\mathbf F$ and one row from $\mathbf G$.
	\end{lemma}
	\begin{proof}
		The $r$ rows of $\mathbf F$ belong to distinct classes. If there were more than $r$ classes, we could choose $r+1$ representative hierarchies $\mathbf H_1,\ldots,\mathbf H_{r+1}$ from distinct classes.
		Fix $x_0\in J$, move it to the origin, and inflate. By compactness of the space of hierarchies there is a single sequence $k_n\to\infty$ along which all $r+1$ hierarchies
		\[
		\widehat\infl^{k_n}(\mathbf H_i-x_0),\qquad 1\le i\le r+1,
		\]
		converge simultaneously. Denote the limits by $\mathbf P_i$. They have a common phase by equivariance and continuity of $\Psi$.
		
		The limits $\mathbf P_i$ are pairwise totally disjoint. The sequence $(k_n)$ is now fixed. Suppose that two of the limits shared a tile after some number $j\geq0$ of further inflations. The depth $j$ is chosen only at this point and does not depend on $n$. Lemma~\ref{le:samephase}(ii), applied with $k=j$ to the two convergent sequences, gives for all large $n$ a tile shared by the corresponding approximating pair at that same depth. Its midpoint $t_n$, in the coordinates centered at $x_0$, converges to the midpoint of the limit tile, so the numbers $t_n$ are bounded. In the original coordinates the shared tile belongs to the $(k_n+j)$th inflations of the two representative rows and has midpoint $\lambda^{k_n+j}x_n$, where
		\[
		x_n=x_0+\lambda^{-(k_n+j)}t_n .
		\]
		Thus the two representative rows eventually agree near $x_n$, since $\lambda^{k_n+j}x_n$ is interior to a common tile. Because $t_n$ is bounded and $k_n\to\infty$, the points $x_n$ converge to $x_0$, so $x_n\in J$ for large $n$. This gives a point of agreement in $J$, contrary to the representatives belonging to distinct classes. The $r+1$ limits are thus totally disjoint and have a common phase, contradicting the definition of $r$. There are exactly $r$ classes, and each contains one row from each family.
	\end{proof}
	
	A related use of inflation to produce an extra disjoint tiling appears in the proof of Barge, \v{S}timac, and Williams \cite[Lemma~5.8]{BSW2013}.
	Here the local pairing yields a uniform estimate because the subdivision of a cell depends only on its configuration.
	
	\begin{lemma}[Matching under inflation]\label{le:match}
		There are constants $m\geq1$, $0<\varepsilon<1$, and $C<\infty$, depending only on $\sigma$ and $h$, with $m$ an integer, such that the following hold for all pairs of families with a common phase.
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item For every cell $c$, the interval $\lambda^mc$ contains a matched cell after $m$ inflations.
			\item Before inflation, every interval of length $2\lambda^mb_+$ contains a matched cell.
			\item For each bounded interval $I$ and $k\geq0$, the unmatched cells after $k$ inflations that meet $\lambda^kI$ have total length at most $C(1+|I|)\lambda^{(1-\varepsilon)k}$.
		\end{enumerate}
	\end{lemma}
	\begin{proof}
		(i) Fix an interval $J\subset c$ as in Lemma~\ref{le:localpair} and a point $x\in J$. By the definition of agreement classes, each paired set of rows eventually agrees near $x$. Let $k$ be the largest of the $r$ agreement depths at $x$. At depth $k$ all pairs agree on a common open neighborhood of $\lambda^kx$ inside $\lambda^kJ$. Within it choose a point that is interior to a tile of every row. Its cell is matched. It also lies in $\lambda^kc$.
		Indeed, the endpoints of $c$ are vertices of rows, and after scaling by $\lambda^k$ they remain vertices of the inflated rows, because each boundary of a parent tile is still a boundary between two of its descendants. Hence the cells after $k$ inflations subdivide $\lambda^kc$, and a cell containing a point of $\lambda^kJ$ lies inside $\lambda^kc$.
		By Lemma~\ref{le:celltypes}, the existence of a matched cell at depth $k$ depends only on the configuration of $c$. It persists at every larger depth, since a matched cell is subdivided into matched cells, which again lie inside the scaled cell $\lambda^{k'}c$. For each configuration, take the least depth at which a matched cell exists. Let $m$ be the larger of $1$ and the maximum of these depths over the finitely many configurations.
		
		(ii) Apply (i) to the two families obtained by taking $m$ successive parents. They again have a common phase by Lemma~\ref{le:families}, and their cells have length at most $b_+$. Dividing an interval of length $2\lambda^mb_+$ by $\lambda^m$ gives an interval of length $2b_+$ in the coordinates of the parents. The parent cells at its two ends may stick out of it. However, a parent cell whose closure contains its midpoint has length at most $b_+$, so it lies entirely inside it. By (i), after scaling by $\lambda^m$ this whole parent cell contains a matched cell after $m$ inflations. The $m$th inflations of the parent families are the original families, so this is a matched cell of the original families.
		
		(iii) When a cell is inflated $m$ times, at least a length $b_-$ of an interval of length at most $\lambda^m b_+$ is matched. Thus the fraction still unmatched is at most $1-\delta$, where $\delta=b_-/(2\lambda^m b_+)\in(0,1)$. Matched cells stay matched.
		After every block of $m$ inflations, the inflated families again have a common phase, so the same estimate applies to each remaining unmatched cell. After $k$ inflations the unmatched length inside $\lambda^kc$ is at most
		\[
		\lambda^k|c|(1-\delta)^{\lfloor k/m\rfloor}
		\leq C\lambda^{(1-\varepsilon)k}|c|.
		\]
		For example, take $\varepsilon=\min\{1/2,-\log(1-\delta)/(m\log\lambda)\}$ and $C=(1-\delta)^{-1}$ in this display. Every unmatched cell after $k$ inflations that meets $\lambda^kI$ lies in $\lambda^kc$ for an original cell $c$ whose closure meets $I$. Among these original cells only the two at the ends of $I$ can stick out of $I$, each by at most $b_+$, so their total length is at most $|I|+2b_+$. Summing over those cells proves (iii).
	\end{proof}
	
	\section{Lattice paths and difference cycles}\label{sec:lattice}
	
	We now encode tiles as lattice edges. A tile that occurs in both families will give the same edge twice, once with each sign. This turns the geometric estimate on unmatched length into an estimate on the number of uncancelled edges.
	
	\subsection{The path of a word}
	
	Recall that a chain is a finite rational sum of directed coordinate edges.
	To keep track of translations, we encode the edge of type $i$ starting at $p$ by $X^pe_i$, where $e_i$ is the $i$th coordinate vector and $X^p=X_1^{p_1}\cdots X_d^{p_d}$. The exponents may be negative. The finite rational sums of these monomials form the \defn{Laurent polynomial ring} $\mathcal R=\Q[X_1^{\pm1},\ldots,X_d^{\pm1}]$, and the chains are the columns of $\mathcal R^d$. The \defn{field of fractions} $\mathcal K$ consists of quotients of Laurent polynomials with nonzero denominator. Multiplication by $X^q$ translates a chain by $q$.
	
	The \defn{boundary} of a chain records the endpoint minus the starting point of each edge, counted with its coefficient. In monomials this gives the row $\partial=(X_1-1,\ldots,X_d-1)$ and the formula
	\[
	\partial c=\sum_{i=1}^d (X_i-1)c_i .
	\]
	Thus the cycles defined in Section~\ref{sec:intro} are exactly the chains of boundary zero. We use the same coefficient norm $\|\cdot\|_1$ for polynomials as for chains. The triangle inequality gives $\|Dc\|_1\leq\|D\|_1\|c\|_1$ for $D\in\mathcal R$ and $c\in\mathcal R^d$. The \defn{height} of a lattice vertex $p$, and of the edges starting there, is $h^\top p$. Distinct lattice vertices have distinct heights by Lemma~\ref{le:independent}.
	
	For a word $w=w_0\cdots w_{s-1}$, its path from $p$ has the polynomial form
	\[
	\mathcal E_p(w)=\sum_{j=0}^{s-1} X^{p+\ab(w_0\cdots w_{j-1})}e_{w_j}.
	\]
	The heights increase strictly along the path. Cancelling consecutive endpoints gives $\partial\mathcal E_p(w)=X^{p+\ab(w)}-X^p$.
	In these coordinates the substitution on edges reads $\sigma_*(X^pe_i)=\mathcal E_{M^\top p}(\sigma(i))$. For $D\in\mathcal R$, denote by $D^{[k]}$ the result of replacing each exponent $q$ in $D$ by $(M^\top)^kq$.
	
	\begin{lemma}[Substituting a path]\label{le:chainaction}
		For $k\geq0$, a word $w$, a chain $c$, and $D\in\mathcal R$,
		\[
		\sigma_*^k\mathcal E_p(w)=\mathcal E_{(M^\top)^kp}(\sigma^k(w)),
		\qquad
		\sigma_*^k(Dc)=D^{[k]}\sigma_*^kc,
		\qquad
		\|D^{[k]}\|_1=\|D\|_1 .
		\]
		Moreover $\partial\sigma_*^kc=(\partial c)^{[k]}$, so $\sigma_*$ takes cycles to cycles.
	\end{lemma}
	\begin{proof}
		When one edge ends at $p+e_i$, its replacement ends at $M^\top p+\ab(\sigma(i))=M^\top(p+e_i)$. The replacement of the next edge starts at this point. Concatenation proves the path formula for $k=1$ and the endpoints give the boundary formula. Translating a single edge by $q$ translates its replacement by $M^\top q$. Linearity therefore gives the formula for $Dc$ when $k=1$, and iteration gives all three identities involving $\sigma_*^k$. Finally $M^\top$ is injective by Lemma~\ref{le:primitive}. Distinct monomials remain distinct in $D^{[k]}$, so their coefficients retain their norm.
	\end{proof}
	
	\subsection{Lifting two families to the lattice}
	
	Fix two families with a common phase and choose one row vertex $o$ as the \defn{base vertex}. By Lemma~\ref{le:samephase}(i), for every vertex $v$ of every row there is a vector $p(v)\in\Z^d$ of height $v-o$. The height map is injective, so this vector, the \defn{lift} of $v$, is unique. A tile of label $i$ starting at $v$ then lifts to the edge $X^{p(v)}e_i$, since its endpoint $v+h_i$ has lift $p(v)+e_i$. In particular a tile shared by two rows has the same lift in both.
	
	After one inflation take $\lambda o$ as base vertex. The lift of $\lambda v$ is then $M^\top p(v)$, because $h^\top M^\top=\lambda h^\top$.
	The children of the tile starting at $v$ read $\sigma(i)$ from $\lambda v$.
	Their lifted edges therefore form the path $\mathcal E_{M^\top p(v)}(\sigma(i))=\sigma_*(X^{p(v)}e_i)$.
	
	Choose points $l<u$ in matched cells. In each row, select the consecutive tiles from the tile covering $l$ through the tile covering $u$, including both end tiles. Add the lifted edges of the selected tiles in the rows of $\mathbf F$ and subtract the corresponding sum for $\mathbf G$. The resulting chain is a \defn{difference cycle}. Indeed, in each row $\alpha$ let $l_\alpha$ be the start of the tile covering $l$ and let $u_\alpha$ be the end of the tile covering $u$. Both covering tiles are selected, so the selected edges of row $\alpha$ form a lattice path from $p(l_\alpha)$ to $p(u_\alpha)$, with boundary $X^{p(u_\alpha)}-X^{p(l_\alpha)}$. The boundary of the chain is therefore
	\[
	\sum_{\alpha\in\mathbf F}\bigl(X^{p(u_\alpha)}-X^{p(l_\alpha)}\bigr)
	-\sum_{\beta\in\mathbf G}\bigl(X^{p(u_\beta)}-X^{p(l_\beta)}\bigr),
	\]
	where $\alpha$ and $\beta$ run over the rows of the two families. Since $l$ lies in a matched cell, the tiles of $\mathbf F$ covering $l$ are the tiles of $\mathbf G$ covering $l$. Hence the starts $l_\alpha$ and $l_\beta$ form the same collection, counted with multiplicity, and the negative terms cancel. The same argument at $u$ cancels the positive terms.
	Let $\mathcal V$ be the collection of all difference cycles obtained by varying the families, the base vertex, and the two points.
	
	\begin{lemma}[Decay of a difference cycle]\label{le:decay}
		With $\varepsilon$ as in Lemma~\ref{le:match}, each $c\in\mathcal V$ satisfies
		\[
		\|\sigma_*^kc\|_1\leq C_c\lambda^{(1-\varepsilon)k}
		\qquad(k\geq0)
		\]
		for a finite constant $C_c$ independent of $k$.
	\end{lemma}
	\begin{proof}
		The chain $\sigma_*^kc$ counts the lifted descendants of the selected tiles, with positive signs for $\mathbf F$ and negative signs for $\mathbf G$.
		In each inflated family a tile occurs in at most one row by total disjointness. Each edge coefficient is therefore $0$, $1$, or $-1$.
		
		Every descendant of a tile covering $l$ or $u$ cancels, since that end tile was selected in both families. Each surviving tile $\tau$ is thus contained in $\lambda^k[l,u]$. If $\tau$ occurred in the other family, its ancestor in that row would meet $(l,u)$, hence would have been selected. Its edge would then have cancelled. It follows that every cell in the interior of $\tau$ is unmatched.
		
		Distinct surviving tiles have distinct lifted edges, so $\|\sigma_*^kc\|_1$ is the number of surviving tiles. Each of them has length at least $h_-$. Hence $h_-\|\sigma_*^kc\|_1$ is at most the integral over the line of the number of surviving tiles covering a point. This number vanishes outside $\lambda^k[l,u]$. The vertices of the rows in this bounded window are finitely many and have Lebesgue measure zero. Every other point covered by a surviving tile lies in an open unmatched cell contained in that tile, and is covered by at most $2r$ tiles, one from each row. Consequently $h_-\|\sigma_*^kc\|_1$ is at most $2r$ times the total length of the unmatched cells meeting $\lambda^k[l,u]$. Lemma~\ref{le:match}(iii) bounds this by $2rC(1+u-l)\lambda^{(1-\varepsilon)k}$. Fixing one representation of $c$ gives the stated constant.
	\end{proof}
	
	\section{The span of the difference cycles}\label{sec:span}
	
	The cycles in $\mathcal V$ come from tilings, whereas the cycle $c_{ab}$ comes from exchanging two letters. To apply the decay estimate of Lemma~\ref{le:decay} to $c_{ab}$, we must express it in terms of cycles in $\mathcal V$. For this purpose we allow the coefficients to lie in the field $\mathcal K$ of rational functions. The boundary extends to a linear form on $\mathcal K^d$, given by the same row $\partial=(X_1-1,\ldots,X_d-1)$.
	
	\begin{lemma}[Span of the difference cycles]\label{le:span}
		The $\mathcal K$-linear span of $\mathcal V$ is $\ker(\partial:\mathcal K^d\to\mathcal K)$.
	\end{lemma}
	
	We shall use the \defn{annihilator} of $\mathcal V$, the space of rows $\eta\in\mathcal K^{1\times d}$ such that $\eta c=0$ for every $c\in\mathcal V$. The boundary row belongs to this space.
	If the span in Lemma~\ref{le:span} were smaller than the kernel, there would be another annihilating row, linearly independent of $\partial$. Indeed, a basis of the span could be extended first to a basis of the kernel and then to one of $\mathcal K^d$. A coordinate functional for a basis vector added in the first extension would have the required property.
	Multiplying by a common denominator, we could take this row to have Laurent-polynomial entries.
	
	We will show that the boundary accounts for the entire annihilator. Each Laurent-polynomial row prescribes a way to place signed masses near the tiles of a family. If the row annihilates the difference cycles, the resulting measure is determined by the phase. We first show that such a measure must vanish. We then recover the boundary row from this vanishing by counting the tiles on a half-line.
	
	\subsection{A measure determined by the phase}
	
	Write $\delta_s$ for the \defn{unit point mass} at $s\in\R$. A \defn{signed point measure} here is a weighted sum of point masses with finitely many nonzero masses in each bounded interval.
	A point carrying nonzero mass is an \defn{atom}, and that mass is its \defn{weight}. We use the \defn{vague topology}, in which measures converge if their integrals against every continuous, compactly supported function converge. For a measure $\mu$, the \defn{translate} $\mu+t$ moves each mass from $s$ to $s+t$.
	
	Fix a Laurent-polynomial row $\eta=(\eta_1,\ldots,\eta_d)$ and write $\eta_i=\sum_q\eta_{i,q}X^q$. To a tile of label $i$ with start $s$, assign a mass $\eta_{i,q}$ at $s+h^\top q$ for each term of $\eta_i$. Adding these contributions over all tiles in all rows of a family $\mathbf F$ gives its \defn{weighted point measure}
	\begin{equation}\label{eq:measure}
		\mu_\eta(\mathbf F)=
		\sum_{\text{tiles of }\mathbf F}
		\ \sum_q \eta_{i,q}\,\delta_{s+h^\top q},
		\qquad i=\text{label of the tile},\quad s=\text{start of the tile}.
	\end{equation}
	Only finitely many shifts $h^\top q$ occur. Let $R_\eta$ be the maximum of their absolute values, with $R_\eta=0$ for the zero row.
	
	For example, take $\eta=\partial$. A tile of label $i$ starting at $s$ then contributes $\delta_{s+h_i}-\delta_s$. The right endpoint of each tile is the left endpoint of the next tile, so all contributions cancel in every complete row. We will show that every row annihilating the difference cycles comes from this boundary calculation.
	
	\begin{lemma}[Dependence on the phase]\label{le:weighted-factor}
		Suppose $\eta c=0$ for every $c\in\mathcal V$. There is a continuous map $Q$ from the solenoid $\Sol$ to signed point measures such that
		\[
		\mu_\eta(\mathbf F)=Q(\Psi(\mathbf F)),
		\qquad Q(y-\flowline(t))=Q(y)-t.
		\]
		For each $R>0$, the restrictions of $Q(y)-x$ to $[-R,R]$, as $y$ varies and $x$ ranges over the atoms of $Q(y)$, take finitely many values.
	\end{lemma}
	\begin{proof}
		We first compare two families $\mathbf F$ and $\mathbf G$ with the same phase. Fix a bounded interval $J$. Choose points $l$ and $u$ in matched cells, one on each side of $J$ and both at distance greater than $R_\eta+h_+$ from $J$. Lemma~\ref{le:match}\textup{(ii)} provides these cells. Form the difference cycle $c$ between $l$ and $u$, using a base vertex $o$.
		Sending $X^p$ to the point mass at $o+h^\top p$ turns multiplication by $X^q$ into translation by $h^\top q$. Consequently $\eta c$ gives the difference of the weighted measures produced by the tiles selected for this cycle. Every tile that contributes to $J$ has its start in $(l,u)$ and is among the selected tiles. Thus $\eta c=0$ implies that $\mu_\eta(\mathbf F)$ and $\mu_\eta(\mathbf G)$ agree on $J$. This holds for every $J$.
		
		The map $\mathbf F\mapsto\mu_\eta(\mathbf F)$ is continuous. To integrate a compactly supported test function, only the tiles within distance $R_\eta$ of its support matter.
		In a convergent sequence of families these finite patches agree row by row after translations tending to zero. The corresponding finite sums of test-function values therefore converge.
		By Lemma~\ref{le:families}, $\Psi$ maps the compact space of families continuously onto $\Sol$. A continuous function constant on the fibers of such a map factors continuously through its image. This gives $Q$. Translating all rows moves every assigned mass by the same translation, which gives the displayed identity by Lemma~\ref{le:phase}.
		
		It remains to check the finiteness assertion, including possible cancellations. Write an atom $x$ as $s+h^\top q$, choosing one tile start $s$ that contributes to it. Each atom within distance $R$ of $x$ comes from a start $s'$ with $|s'-s|\le R+2R_\eta$. The differences $s'-s$ in this interval take finitely many values by Lemma~\ref{le:samephase}\textup{(i)}.
		Adding the finitely many shifts gives a finite list of positions relative to $x$.
		Each coefficient $\eta_{i,q}$ contributes at most once per row at a given position, so the weights also belong to a finite set. This proves the assertion.
	\end{proof}
	
	\subsection{Why the measure vanishes}
	
	A \defn{period} of a measure $\mu$ is a number $t\ne0$ such that $\mu-t=\mu$.
	We need two facts. A nonzero measure obtained continuously from the solenoid as above must have a period. On the other hand, the tile starts of a family cannot support a nonzero periodic measure of the form~\eqref{eq:measure}.
	
	\begin{lemma}[Periodicity]\label{le:periodic}
		Let $G$ be a compact metrizable abelian group and $\xi:\R\to G$ a continuous homomorphism with dense image. Suppose $Q$ is a continuous map from $G$ to signed point measures with $Q(y-\xi(t))=Q(y)-t$. Assume that for every $R>0$ the restrictions of $Q(y)-x$ to $[-R,R]$, over all $y\in G$ and all atoms $x$ of $Q(y)$, take finitely many values. Then either $Q$ is identically zero or every $Q(y)$ has a period.
	\end{lemma}
	\begin{proof}
		If one phase gives the zero measure, so does its dense translation orbit. Continuity then gives $Q=0$. Assume henceforth that all the measures are nonzero. There is $g>0$ such that each interval of length $g$ contains an atom of every $Q(y)$. Otherwise, translating the centers of successively longer empty intervals to the origin would give phases $y_j$ with $Q(y_j)\to0$. A subsequential limit of $y_j$ would give the zero measure.
		
		Consider the set $A$ of phases $y$ for which $Q(y)$ has an atom at the origin. On $A$ record the restriction of $Q(y)$ to $[-g,g]$. This record contains the origin and its two neighboring atoms, including their weights. The set $A$ is closed and the record is locally constant on $A$. To see both assertions, let $y_j\in A$ converge to $y$. On $[-g-1,g+1]$ there are only finitely many possible restrictions. Each restriction that occurs infinitely often agrees with $Q(y)$ on $(-g-1,g+1)$, by testing against functions supported in this open interval.
		The larger window is needed here: functions supported in its interior detect atoms at both endpoints of the smaller interval $[-g,g]$, which functions supported in $(-g,g)$ would miss.
		It follows that $y\in A$ and that the restrictions to $[-g,g]$ eventually agree with $Q(y)$.
		
		The phases in $A$ giving different records thus lie in disjoint compact sets, one for each of the finitely many records. There is a neighborhood $U$ of zero in $G$ such that
		\[
		y,y'\in A,\quad y'-y\in U
		\quad\Longrightarrow\quad
		Q(y')|_{[-g,g]}=Q(y)|_{[-g,g]}.
		\]
		Indeed, the differences between two compact sets with different records form a compact set disjoint from zero. There are only finitely many pairs of such sets.
		
		Fix $\mu=Q(y)$. It has infinitely many atoms $x$ to the right of zero. The corresponding phases $y-\xi(x)$ belong to $A$, so compactness gives distinct atoms $a<b$ whose phases differ by an element of $U$ (shrink $U$ to a symmetric neighborhood first).
		The measures $\mu-a$ and $\mu-b$ therefore agree around the origin. Whenever they share an atom at $v$, move $v$ to the origin in both measures. Their phases still differ by $\xi(a-b)$, because the same element $\xi(v)$ was subtracted from each. The displayed implication shows that the two neighboring atoms agree as well, including their weights.
		Starting at zero and proceeding in both directions reaches every atom. Thus $\mu-a=\mu-b$, and $b-a$ is a period.
	\end{proof}
	
	For sets of points with a positive minimum separation and a uniform upper bound on gaps, Kellendonk and Lenz~\cite{KellendonkLenz2013} give a related periodicity theorem.
	
	\begin{lemma}[Vanishing of the weighted measure]\label{le:descent}
		If $\eta$ annihilates $\mathcal V$, then $\mu_\eta(\mathbf F)=0$ for every family $\mathbf F$.
	\end{lemma}
	\begin{proof}
		Apply Lemma~\ref{le:periodic} to the map of Lemma~\ref{le:weighted-factor}, with $G=\Sol$ and $\xi=\flowline$. Suppose some $\mu_\eta(\mathbf F)$ were nonzero. It would have a positive period $t$, and one of its atoms $x$ would give atoms $x+nt$ for all integers $n\ge0$. Each atom is a tile start in one of the $r$ rows, translated by one of the finitely many shifts $h^\top q$. Along an infinite set of indices the row and the shift are both fixed. In this row put $s_n=x+nt-h^\top q$, and fix the least such index $n_0$.
		
		For each of these $n>n_0$, let $w_n$ be the word of tiles between $s_{n_0}$ and $s_n$.
		The rational column $\ab(w_n)/(n-n_0)$ has height $t$ because $H(w_n)=s_n-s_{n_0}=(n-n_0)t$.
		Rational independence of the entries of $h$ makes height injective on $\Q^d$.
		Thus all these rational columns are the same. By Lemma~\ref{le:balance}, $\ab(w_n)-H(w_n)\hat f$ is bounded uniformly in $n$. Division by $n-n_0$ shows that the common rational column is $t\hat f$. Since $d\ge2$, two of its positive rational entries have a rational ratio. Their ratio is also the ratio of the corresponding entries of $f$, contradicting Lemma~\ref{le:independent}.
	\end{proof}
	
	\subsection{Recovering the boundary from one-sided tile counts}
	
	We have proved that an annihilating row assigns zero total weight at every point.
	To identify the row itself, cut each row of a family at a vertex and retain the tiles to its right. The boundary of the resulting path records its initial vertex. The cancellations of the weighted measure persist far to the right, so cutting also changes the weighted measure only near the initial vertices.
	
	Fix a family, choose a base vertex $o$, and write $p(s)$ for the lift of each tile start $s$ relative to $o$. In row $\alpha$ choose a vertex $v_\alpha$. For each letter $i$ let $\mathsf H_i$ be the \defn{one-sided series of tile starts}, the sum of $X^{p(s)}$ over starts of tiles of label $i$ at or to the right of $v_\alpha$, summed over the rows and counted with multiplicity. Put $\mathsf H=(\mathsf H_1,\ldots,\mathsf H_d)^\top$.
	We treat each series as a list of coefficients indexed by $\Z^d$. Below each fixed height it has only finitely many terms. Multiplication by a Laurent polynomial is well-defined, since multiplication by a monomial simply shifts the list of coefficients.
	
	\begin{lemma}[The two boundary terms]\label{le:boundary-terms}
		Suppose $\mu_\eta(\mathbf F)=0$. Then $Y=\eta\mathsf H$ is a Laurent polynomial and
		\[
		Z=\partial\mathsf H=-\sum_{\alpha=1}^r X^{p(v_\alpha)}\ne0.
		\]
		In particular, $(Z\eta-Y\partial)\mathsf H=0$.
	\end{lemma}
	\begin{proof}
		An edge of type $i$ from $p$ to $p+e_i$ contributes $X^{p+e_i}-X^p$ to $\partial\mathsf H$. Along each row the terms telescope, leaving the negative of the monomial at its initial vertex. These initial terms all have the same sign.
		
		Each omitted tile starts to the left of some $v_\alpha$. It can contribute no mass above $\max_\alpha v_\alpha+R_\eta$. Beyond this point the measure from the retained tiles agrees with the full weighted measure, which vanishes. The coefficient of $X^p$ in $Y$ is the retained mass at $o+h^\top p$, because distinct lattice points have distinct heights.
		Thus $Y$ has no terms above a fixed height. It has only finitely many terms below this height as well, so it is a Laurent polynomial. Finally, $(Z\eta-Y\partial)\mathsf H=ZY-YZ=0$.
	\end{proof}
	
	\begin{lemma}[Independence of the one-sided series]\label{le:onesided}
		If a Laurent-polynomial row $V$ satisfies $V\mathsf H=0$, then $V=0$.
	\end{lemma}
	\begin{proof}
		Suppose the entry $V_i$ is nonzero for some $i$. We replace the lattice exponents by integer exponents in such a way that $V_i$ remains nonzero. Choose positive integers $u_1,\ldots,u_d$ so that, for $u=(u_1,\ldots,u_d)^\top$, the integers $u^\top p$ are distinct on the exponents $p$ appearing in $V_i$. For example, take $u_j=B^{j-1}$. For each pair of distinct exponents, equality excludes only the finitely many integer roots of a nonzero polynomial in $B$.
		
		Replace $X^p$ by $z^{u^\top p}$ and write $V_i(z)$ and $\mathsf H_i(z)$ for the resulting Laurent polynomial and series, using the same notation for the other entries.
		The retained tiles of each row form a ray beginning at $v_\alpha$. Along it each step of type $j$ increases the integer exponent by $u_j\ge1$, so for every cutoff $N$ the ray has only finitely many starts of exponent at most $N$. There are finitely many rays and finitely many monomials in $V$. Hence each series has a lowest possible exponent, and each coefficient of $V(z)\mathsf H(z)$ up to exponent $N$, as well as the sum of these coefficients, is a finite sum. Each such coefficient is the sum of the coefficients of $V\mathsf H$ at the finitely many lattice exponents $p$ with $u^\top p$ equal to the given integer. The identity $V(z)\mathsf H(z)=0$ therefore holds coefficient by coefficient. Below, all sums up to exponent $N$ are formed in this finite way before the limit $N\to\infty$ is taken.
		The chosen entry of $V(z)$ is nonzero. Divide all entries by their largest common power of $1-z$ to obtain a Laurent-polynomial row $U(z)$ with $U(1)\ne0$ and $U(z)\mathsf H(z)=0$. Cancellation is valid because multiplying a nonzero series with a lowest exponent by $1-z$ preserves its lowest coefficient.
		
		We now count terms in this last identity. Let $A_j(N)$ be the total number of retained starts of label $j$ whose integer exponent is at most $N$. In a single row, the exponent at the $n$th step, divided by $n$, tends to $u^\top f$, because the counts in the first $n$ tiles divided by $n$ tend to $f$. Since the exponents increase, the number of starts included up to exponent $N$, divided by $N$, tends to $1/(u^\top f)$.
		The proportion of those starts of label $j$ tends to $f_j$. Summing over the $r$ rows gives
		\[
		\lim_{N\to\infty}\frac{A_j(N)}{N}=\frac{rf_j}{u^\top f}.
		\]
		Write $U_j(z)=\sum_m b_{j,m}z^m$. Summing the coefficients of $U(z)\mathsf H(z)=0$ up to exponent $N$ gives the finite identity
		\[
		0=\sum_{j,m}b_{j,m}A_j(N-m).
		\]
		Divide by $N$ and pass to the limit. A fixed shift $m$ leaves each limiting density unchanged, so $\sum_j U_j(1)f_j=0$. This is a nonzero rational relation among the entries of $f$, contrary to Lemma~\ref{le:independent}.
	\end{proof}
	
	\begin{proof}[Proof of Lemma~\ref{le:span}]
		Let $\eta$ be a Laurent-polynomial row annihilating $\mathcal V$. Fix a family $\mathbf F$, which exists by Lemma~\ref{le:families}. Lemma~\ref{le:descent} gives $\mu_\eta(\mathbf F)=0$.
		Lemmas~\ref{le:boundary-terms} and~\ref{le:onesided} give $Z\eta-Y\partial=0$ with $Z\ne0$. Hence $\eta=(Y/Z)\partial$ over $\mathcal K$. By the linear algebra at the beginning of the section, the difference cycles span the kernel.
	\end{proof}
	
	\section{From lattice cycles to pure point spectrum}\label{sec:pisot-final}
	
	\subsection{Removing a denominator}
	
	Lemma~\ref{le:span} expresses the square cycle $c_{ab}$ as a linear combination of difference cycles with coefficients in $\mathcal K$. Once the denominators are cleared, Lemma~\ref{le:decay} bounds the inflated chain associated with $Dc_{ab}$ for some nonzero Laurent polynomial $D$. To recover the bound for $c_{ab}$, we need to control the cancellation caused by adding the translates in $D$.
	
	Recall that $D^{[k]}$ replaces each monomial $X^q$ of $D$ by $X^{(M^\top)^kq}$. The height of the associated translation is multiplied by $\lambda^k$. The interval of heights occupied by the inflated paths also grows by $\lambda^k$. It is this equality of scales that makes the next bound uniform in $k$.
	
	\begin{lemma}[Division on a bounded interval of heights]\label{le:denominator}
		Let $D\in\mathcal R$ be nonzero and let $L>0$. There exists a constant $K$, depending only on $D,L$, and the chosen tile lengths, with the following property. If every edge of a chain $w$ starts at a height in $[0,\lambda^kL]$, then
		\[
		\|w\|_1\le K\|D^{[k]}w\|_1 .
		\]
	\end{lemma}
	\begin{proof}
		Choose the term $d_0X^{q_0}$ of $D$ of least height. It is unique by the rational independence of the tile lengths. Factoring it out gives $D=d_0X^{q_0}(1+Q)$. If $Q=0$, multiplication by $D^{[k]}$ translates the chain and multiplies each coefficient by $d_0$, so $K=1/|d_0|$ works.
		
		Suppose $Q\ne0$ and let $\delta>0$ be the smallest height of a monomial in $Q$. Each term of $Q^{[k]}$ translates an edge up by at least $\lambda^k\delta$. Choose an integer $m>L/\delta$. The finite geometric sum gives
		\[
		\left(\sum_{j=0}^{m-1}(-Q^{[k]})^j\right)(1+Q^{[k]})w
		=w-(-Q^{[k]})^m w .
		\]
		Every edge in the last term starts at height at least $m\lambda^k\delta>\lambda^kL$. Restricting the identity to edges starting at heights at most $\lambda^kL$ therefore recovers $w$. The strict inequality $m\delta>L$ matters here: the restriction keeps edges at height exactly $\lambda^kL$, so with equality an edge of the remainder could survive it.
		Restriction can only decrease the norm. Since $\|Q^{[k]}\|_1=\|Q\|_1$ and a monomial translation preserves the norm, the asserted bound holds with $K=|d_0|^{-1}\sum_{j=0}^{m-1}\|Q\|_1^j$.
	\end{proof}
	
	\begin{proof}[Proof of Theorem~\ref{th:cycle}]
		Fix distinct letters $a,b$. The paths of $ab$ and $ba$ have the same endpoints, so their difference $c_{ab}$ belongs to $\ker\partial$.
		Lemma~\ref{le:span} and a common denominator give difference cycles $c_1,\ldots,c_s$, polynomials $D_1,\ldots,D_s\in\mathcal R$, and a nonzero $D\in\mathcal R$ such that
		\[
		Dc_{ab}=\sum_{i=1}^s D_i c_i .
		\]
		Applying $\sigma_*^k$, using its action on monomials from Section~\ref{sec:lattice}, and then applying Lemma~\ref{le:decay}, we obtain
		\[
		\|D^{[k]}\sigma_*^k c_{ab}\|_1
		\le \sum_{i=1}^s \|D_i\|_1\|\sigma_*^kc_i\|_1
		\le C_{a,b}\lambda^{(1-\varepsilon)k}.
		\]
		The two paths forming $\sigma_*^kc_{ab}$ are those of $\sigma^k(ab)$ and $\sigma^k(ba)$. Both start at height zero and end at height $\lambda^k(h_a+h_b)$. Applying Lemma~\ref{le:denominator} with $L=h_a+h_b$ bounds $\|\sigma_*^k c_{ab}\|_1$ by the same power of $\lambda$.
		For fixed $\sigma$ and $h$, the constants can be maximized over the finitely many pairs of distinct letters.
		
		It remains to identify what this norm counts. Each path traverses its edges in strictly increasing order of height. Two edges in the paths agree exactly when their labels and starting heights agree, since the height map is injective on $\Z^d$. Thus all common edges can be matched simultaneously in the two tagged words and every tagged match is a common edge. If there are $t$ common edges, each path has $|\sigma^k(ab)|-t$ unmatched edges, since the two words have the same length. The norm counts the unmatched edges of both paths, whereas $A_k(a,b)$ counts the letters deleted from one. This proves
		\[
		2A_k(a,b)=\|\sigma_*^k c_{ab}\|_1 .\qedhere
		\]
	\end{proof}
	
	\subsection{The periodic tiling with period word \texorpdfstring{$ab$}{ab}}
	
	We use a criterion of Barge, \v{S}timac, and Williams for passing from local tile agreement to spectrum. Write $\infl$ for inflation followed by subdivision, applied also to tilings made by repeating a finite word.
	Two such tilings $P$ and $P'$ are \defn{densely eventually coincident} if every nonempty open interval contains a point $x$ for which, at some depth $k\ge1$, the point $\lambda^kx$ lies in the interior of a tile common to $\infl^kP$ and $\infl^kP'$. Using interiors removes all conventions at tile endpoints.
	
	\begin{lemma}[Periodic-tiling criterion {\cite[Theorem~3.1]{BSW2013}}]\label{le:bsw}
		Consider a primitive, aperiodic substitution tiling system on the line with finite local complexity and Pisot inflation factor $\lambda$. Let $Q$ be a finite patch of consecutive tiles, taken from a tiling of the system, that covers an interval of length $L>0$.
		Repeat $Q$ with period $L$ to obtain $P$. If $v/L$ is irrational and $P$ and $P-v$ are densely eventually coincident, then the translation flow of the substitution tiling system has pure point spectrum.
	\end{lemma}
	
	This is the one-dimensional form of the criterion. In dimension one the Pisot hypothesis on the expansion means that the other conjugates of $\lambda$ have modulus less than one. The criterion asks for complete rational independence of the translation $v$ from the period lattice $L\Z$, which means that rotation by $v$ is minimal on the circle $\R/L\Z$.
	Equivalently, the integer multiples of $v$ are dense modulo $L$, and this holds precisely when $v/L\notin\Q$. This is a density statement for a discrete group of rotations of a circle. It should be distinguished from the density of the continuous-time line $\flowline$ in the solenoid in Lemma~\ref{le:phase}, which comes from the rational independence of the letter frequencies. The criterion uses the periodic tiling as a test object for the flow on the space of legal tilings; the periodic tiling itself need not be legal.
	
	\begin{proposition}[Pure point spectrum for the tiling flow]\label{pr:flow}
		The Perron tiling flow of an irreducible Pisot substitution has pure point spectrum.
	\end{proposition}
	\begin{proof}
		For a one-letter alphabet the flow is periodic. Suppose $d\ge2$. Every legal two-sided sequence contains every letter, so it contains an adjacent pair of distinct letters. Denote this pair by $ab$. Since $ab$ is legal, its two tiles form a patch of consecutive tiles taken from a tiling in $\mathcal X_\sigma$, as Lemma~\ref{le:bsw} requires.
		Repeat the word $ab$ with its first tile starting at zero.
		The resulting tiling $P$ has period $L=h_a+h_b$. Its translate $P-h_a$ reads $ba$ on the same interval $[0,L)$. By Lemma~\ref{le:independent}, $h_a$ and $h_b$ are rationally independent, so $h_a/L$ is irrational.
		
		At depth $k$, the period $[0,\lambda^kL)$ in the first tiling reads $\sigma^k(ab)$, and the same period in the second reads $\sigma^k(ba)$.
		Theorem~\ref{th:cycle} bounds the number of tiles of the first word that fail to coincide with a tile of the second. Each of these tiles has length at most $h_+$. Rescaling to the original period, the total length outside the interiors of common tiles is at most
		\[
		\lambda^{-k}h_+ A_k(a,b)\le C h_+\lambda^{-\varepsilon k}.
		\]
		Here the finitely many rescaled vertices in a period contribute zero length.
		By periodicity the same estimate holds in every interval $[jL,(j+1)L)$ with $j\in\Z$.
		
		Every nonempty open interval contains a subinterval $J$ of positive length inside one such period. Choose $k\ge1$ so that the last bound is smaller than $|J|$. Some $x\in J$ then lies in the rescaled interior of a common tile. This proves dense eventual coincidence for $P$ and $P-h_a$.
		Primitivity follows from Lemma~\ref{le:primitive}. The tilings have finite local complexity because bounded intervals meet boundedly many letters from a finite alphabet, and they are aperiodic because a tiling period would make its ordered label sequence periodic, contrary to Lemma~\ref{le:independent}. Lemma~\ref{le:bsw} now gives pure point spectrum.
	\end{proof}
	
	\subsection{Passing from the tiling flow to the symbolic shift}
	
	The time between two consecutive vertices in the tiling is $h_{x_0}$.
	The balance bound of Lemma~\ref{le:balance} says that the time to pass $n$ consecutive tiles differs from $n\bar h$ by a bounded amount. We use that bound to change the vertical coordinate of the suspension so that successive returns have constant time $\bar h$.
	
	\begin{lemma}[Changing the roof to its mean]\label{le:roof}
		The suspension with roof $h_{x_0}$ is measurably conjugate, as a flow, to the suspension of the same shift with constant roof $\bar h$, equipped with the image of the invariant probability.
	\end{lemma}
	\begin{proof}
		Put $g(x)=h_{x_0}-\bar h$. For $n>0$ let $S_ng(x)=\sum_{j=0}^{n-1}g(T^jx)$, put $S_0g(x)=0$, and for $n<0$ put $S_ng(x)=-\sum_{j=n}^{-1}g(T^jx)$. Lemma~\ref{le:balance} gives $|S_ng(x)|\le C$ for all $n\in\Z$ and all $x\in\Omega(\sigma)$.
		Consequently
		\[
		u(x)=-\sup_{n\in\Z}S_ng(x)
		\]
		is a bounded Borel function. Since $S_ng(Tx)=S_{n+1}g(x)-g(x)$ and $n+1$ ranges over all integers, taking the supremum gives $u(Tx)-u(x)=g(x)=h_{x_0}-\bar h$. The minus sign in the definition of $u$ is what gives this sign. With $+\sup$ in its place we would obtain $-g(x)$, which is incompatible with the gluing below.
		
		For a positive roof $r$ write $[x,s]_r$ for the point of the suspension represented by $(x,s)$, so $[x,s+r(x)]_r=[Tx,s]_r$. Define
		\[
		F([x,s]_h)=[x,s+u(x)]_{\bar h}.
		\]
		The identity $h_{x_0}+u(x)=\bar h+u(Tx)$ ensures that $F$ respects the identification at the top of a tile. Subtracting $u(x)$ gives its inverse.
		Both maps are Borel, as one sees on each half-open fundamental domain by partitioning according to the integer number of roofs crossed by the change of coordinate. Adding time to $s$ commutes with $F$, so $F$ intertwines the two flows.
	\end{proof}
	
	\begin{proof}[Proof of Theorem~\ref{th:pisot}]
		The one-letter case was settled in Section~\ref{sec:psc-setting}. For $d\ge2$, the tiling flow has pure point spectrum by Proposition~\ref{pr:flow}, so its time-$\bar h$ map has pure point spectrum as well. Indeed, every flow eigenfunction is an eigenfunction of this map, and the flow eigenfunctions already span a dense subspace.
		
		In the constant-roof coordinates supplied by Lemma~\ref{le:roof}, represent each point uniquely by $(x,s)$ with $0\le s<\bar h$. The time-$\bar h$ map is $(x,s)\mapsto(Tx,s)$. Hence the projection $(x,s)\mapsto x$ intertwines the time-$\bar h$ map with $T$. The time-$\bar h$ map preserves the invariant probability of the suspension, so the image of this probability under the projection is a shift-invariant Borel probability on $\Omega(\sigma)$. By unique ergodicity of the shift, this image is $\nu_\sigma$. Thus the functions of $x$ alone form a closed copy of $L^2(\nu_\sigma)$ in the $L^2$ space of the suspension. This subspace is invariant under both the time-$\bar h$ map and its inverse. Orthogonal projection onto it therefore commutes with the time-$\bar h$ operator and sends each of its eigenfunctions to a shift eigenfunction or zero.
		The projections span a dense subspace of $L^2(\nu_\sigma)$, as required.
	\end{proof}
	
	\section*{Acknowledgments}
	We are grateful to Slavik Koval for formalizing the proofs of Sections~\ref{sec:intro}--\ref{sec:pisot-final} in Lean and verifying them (Section~\ref{sec:lean}). Yuval Peres is supported by the National Natural Science Foundation of China under Grant No.~W2531011.

\end{document}